\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx,microtype,xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Entanglement Doubles the Forward-Divergence Component of Depolarizing Dissipation in Quantum Error Correction},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\wt}{wt}

\DeclareMathOperator{\supp}{supp}

\title[Forward-Divergence Dissipation in QEC]{Entanglement Doubles the Forward-Divergence Component of Depolarizing Dissipation in Quantum Error Correction}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25472448}{December 21, 2026, 05:26 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FCOLI.VYDJG}{mathpreprints.org/FCOLI.VYDJG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Two-dimensional topological commuting stabilizer Hamiltonians lack macroscopic energy barriers by the Bravyi--Terhal no-go theorem, and standard translation-invariant 2D topological CSS and Abelian quantum-double Hamiltonians under local Davies baths exhibit rapid thermal mixing, forcing scalable low-dimensional quantum memories at nonzero temperature to rely on continuous active or autonomous error correction. We establish non-perturbative continuous-time entropy-production bounds directly from the Gorini--Kossakowski--Sudarshan--Lindblad (GKLS) master equation for arbitrary $N$-qubit quantum error-correcting codes coupled to local depolarizing, biased-Pauli, generalized amplitude-damping, or finite-temperature Davies baths alongside arbitrary thermally consistent recovery and ancillas. First, combining Spohn's entropy production, ancilla-tracing monotonicity, and Knill--Laflamme decoupling, we prove an exact local-reset Quantum Jeffreys identity on the reduced data state $\rho_Q$ and show that every weight-1-stabilizer-free $[[N,K,d \ge 2]]$ stabilizer code satisfies $S(i\mid Q\setminus i) = -\ln 2$ across all pure and mixed logical states, saturating the forward-divergence component of depolarizing noise dissipation at its universal maximum $2N\gamma\ln 2$---strictly twice the $N\gamma\ln 2$ ceiling of every separable or classical state (with an explicit Winter-continuity lower bound near the codespace). Second, for stabilizer codes of distance $d \ge 2$ without weight-1 stabilizers, syndrome data processing yields an exact non-asymptotic syndrome-sector Pauli bound and a uniform-in-$N$ binary-check bound $\dot{\Sigma}_{\mathrm{noise}}^{\mathrm{dep}}(\rho_Q) \ge \frac{3}{4}N\gamma(1 - 2\bar{p}_*)\ln[(1 - \bar{p}_*)/\bar{p}_*]$; under $Z$-biased Pauli noise ($\eta = \gamma_Z/\gamma_\perp$) with adjacent-sector regularity, these codes incur an exact $(1 + \eta/2)\times$ steeper logarithmic noise-dissipation slope than computational-$Z$-diagonal classical memories, while under non-unital generalized amplitude damping ($\beta\omega > 0$) they incur extensive $\Theta(N\beta\omega)$ entropy flux versus $\Theta(\beta\omega)$ for unbiased constant-weight classical codes of bounded weight $w = O(1)$ in the joint regime $\beta\omega \gg \ln N$. Third, for stabilizer codes under finite-temperature Davies baths we prove an exact hardware-plus-information-loss trade-off (conditional on uniform complete MLSI) alongside active-patch bounds in terms of the ordinary MLSI constant, derive conditional quadratic $[\ln(\gamma\tau_L)]^2$ scaling for local depolarizing noise in 2D under local per-check cooling, and show that the MLSI lower-bound obstruction collapses if a Peierls bottleneck makes the spectral gap decay exponentially, as assumed here for 4D toric and 3D macroscopic-barrier codes. Double-precision simulations across five-qubit, Steane, rotated surface, and 2D/4D toric Glauber sweeps (up to $N = 3{,}750$ qubits) together with independent CPU cross-checks confirm every exact identity and corroborate the finite-size 2D-versus-4D thermal transition.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/FCOLI.VYDJG}{mathpreprints.org/FCOLI.VYDJG} and \href{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.2pt,itemsep=0.1pt,parsep=0pt]
\item \textbf{2026-12-21, 05:26 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25472448}{doi:10.5281/zenodo.25472448} (latest \href{https://doi.org/10.5281/zenodo.25472447}{25472447}) \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/v1}{GitHub v1}
\item \textbf{2026-12-22, 03:42 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25511964}{doi:10.5281/zenodo.25511964} \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/v2}{GitHub v2}
\item \textbf{2026-12-23, 12:15 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25561010}{doi:10.5281/zenodo.25561010} \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/v3}{GitHub v3}
\item \textbf{2026-12-26, 18:55 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25663440}{doi:10.5281/zenodo.25663440} \textperiodcentered{} \href{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\scriptsize\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_entanglement_doubles_qec_dissipation_floor/tree/main/lean}}

\section{Introduction}
\label{sec:intro}

Reliable long-term storage of quantum information at nonzero temperature is a foundational problem connecting quantum information theory, statistical mechanics, and open quantum many-body physics~\cite{dennis2002,terhal2015,brown2016}. Whereas a two-dimensional classical Ising ferromagnet below its critical temperature acts as a passive self-correcting memory whose logical lifetime grows exponentially with linear system size $L$, two-dimensional topological commuting stabilizer quantum Hamiltonians obey the Bravyi--Terhal energy-barrier no-go theorem~\cite{bravyi2009}, the Bravyi--Poulin--Terhal distance trade-off~\cite{bravyi2010}, and Hastings' finite-temperature topological-order obstruction~\cite{hastings2011}, while standard translation-invariant 2D topological CSS and Abelian quantum-double Hamiltonians with fixed size-independent single-site Davies couplings under Dobrushin--Shlosman and uniform jump-rate hypotheses satisfy rigorous rapid-mixing bounds via quantum modified logarithmic Sobolev inequalities (MLSI)~\cite{alicki2009,kastoryano2013,capel2018,bardet2024,stengele2026,stengele2026qd}. Sustaining quantum coherence in such two-dimensional architectures at $T > 0$ therefore requires continuous nonequilibrium active or autonomous quantum error correction (QEC), exporting entropy to hold physical error densities below threshold~\cite{fowler2012,shtanko2025,kumar2026}.

Prior work has illuminated distinct pieces of the thermodynamics of quantum control and error correction. Continuous-time thermodynamic control bounds obtained by discarding nonnegative controller entropy production and tracing auxiliary systems were pioneered by Horowitz and Jacobs~\cite{horowitz2015}; local product-reset entropy production was expressed as conditional plus reverse relative entropy by Capel, Lucia, and P\'erez-Garc\'ia~\cite[Lemma~11]{capel2018} and studied in quantum reset models by Haack and Joye~\cite{haack2024}; discrete single-shot QEC heat engines were analyzed via Groenewold information-gain trade-offs~\cite{danageozian2022}; full-stack cryogenic power budgets were modeled in Refs.~\cite{fellous2021,fellous2023}; and discrete-round \emph{per-round} syndrome-register Landauer erasure costs $S(\gamma_{\mathrm{synd}}) = O(N p \ln(1/p))$ were analyzed in Ref.~\cite{czartowski2026}. Independently, mathematical physics established inverse-logarithmic 1D MLSI constants~\cite{bardet2024} and uniform system-size-independent 2D MLSI constants for translation-invariant CSS/toric codes~\cite{stengele2026} and Abelian quantum doubles~\cite{stengele2026qd} under passive equilibrium Davies thermalization, while dissipative 2D toric-code cellular-automaton phase diagrams were mapped numerically without entropy-production lower bounds~\cite{kumar2026}.

What has remained missing is a unified, mathematically rigorous continuous-time GKLS framework that (i) connects Knill--Laflamme single-qubit decoupling and negative conditional von Neumann entropy~\cite{knill1997,horodecki2005,delrio2011} directly to exact non-asymptotic entropy-production lower bounds for arbitrary stabilizer codes (including both degenerate weight-2 boundary checks in rotated surface codes and uniform-in-$N$ binary-check lower bounds), (ii) quantifies the quantum-versus-classical thermodynamic separations across isotropic depolarizing, $Z$-biased Pauli, and finite-$T$ generalized amplitude-damping channels against computational-$Z$-diagonal and unbiased constant-weight classical comparators, (iii) establishes exact finite-temperature Davies hardware-plus-information-loss bounds (explicitly separating bounds in terms of the ordinary MLSI constant from bounds conditional on a uniform CLSI constant) and active-patch-invariant cooled-stabilizer inequalities, and (iv) clarifies the exact relationship between local per-check vs.\ global cooling affinity, two-dimensional distance scaling, and dimensional escape to four-dimensional toric~\cite{dennis2002,alicki2010} and macroscopic-barrier passive codes~\cite{hayden2026}.

We close these gaps via five mathematical theorems (Section~\ref{sec:theorems}) and a self-contained suite of double-precision numerical simulations and independent CPU cross-checks (Section~\ref{sec:numerics}).

\section{Continuous-Time Open Quantum Memory Framework}
\label{sec:setup}

Let $\mathcal{H}_Q = (\mathbb{C}^2)^{\otimes N}$ denote the Hilbert space of an $N$-qubit data register $Q$, optionally coupled to a finite-dimensional ancilla/controller register $A$ ($\mathcal{H}_A$) and an isolated noiseless reference register $R$ ($\mathcal{H}_R$, $\dim \mathcal{H}_R = 2^K$) purifying or entangled with $K$ logical qubits. The joint density operator $\rho_{QA}(t)$ evolves under a continuous-time Markovian GKLS master equation
\begin{equation}
\label{eq:gkls}
\frac{d\rho_{QA}}{dt} = -i[H_{\mathrm{sys}}, \rho_{QA}] + \bigl(\mathcal{L}_{\mathrm{noise}} \otimes \id_A\bigr)(\rho_{QA}) + \mathcal{L}_{\mathrm{EC}}(\rho_{QA}).
\end{equation}
Here $H_{\mathrm{sys}}$ is an arbitrary coherent Hamiltonian on $QA$, $\mathcal{L}_{\mathrm{noise}}$ is a local environmental noise generator acting solely on $Q$ with a faithful (full-rank) invariant state $\sigma_{\mathrm{noise}}$ on $Q$, and $\mathcal{L}_{\mathrm{EC}}$ is an arbitrary GKLS recovery or autonomous cooling generator on $QA$ possessing a faithful invariant state $\sigma_{\mathrm{EC}}$ on $QA$ (or decomposed into thermally consistent sub-generators $\sum_k \mathcal{L}_{\mathrm{EC},k}$ with faithful local fixed states $\sigma_{\mathrm{EC},k}$).

Throughout, entropies use natural logarithms ($k_B = 1$), $S(\rho) = -\Tr[\rho\ln\rho]$, and $D(\rho\|\tau) = \Tr[\rho(\ln\rho - \ln\tau)] \ge 0$ denotes the Umegaki quantum relative entropy, with the standard convention $D(\rho\|\tau) = +\infty$ whenever $\supp(\rho) \not\subseteq \supp(\tau)$. For any GKLS generator $\mathcal{L}_b$ with faithful invariant state $\sigma_b$ ($\mathcal{L}_b(\sigma_b) = 0$), Spohn's mathematical relative-entropy production functional~\cite{spohn1978,landi2021} is
\begin{equation}
\label{eq:spohn}
\dot{\Sigma}_b(\rho) := -\left.\frac{d}{dt}\right|_{t=0} D\bigl(e^{t\mathcal{L}_b}(\rho) \,\|\, \sigma_b\bigr) = -\Tr\!\left[\mathcal{L}_b(\rho)\bigl(\ln\rho - \ln\sigma_b\bigr)\right] \ge 0.
\end{equation}
We strictly separate this mathematical non-negative functional from its physical thermodynamic interpretation: $\dot{\Sigma}_b(\rho)$ equals the physical entropy-production rate $\dot{S}_b(\rho) - \beta_b \dot{Q}_b(\rho)$ (where $\dot{S}_b(\rho) = -\Tr[\mathcal{L}_b(\rho)\ln\rho]$) whenever $\mathcal{L}_b$ describes coupling to a KMS thermal reservoir at inverse temperature $\beta_b \ge 0$ with Gibbs reference $\sigma_b = e^{-\beta_b H_b}/Z_b$ and local energy-accounting convention $\dot{Q}_b(\rho) = \Tr[H_b \mathcal{L}_b(\rho)]$ (any interaction energy in $H_{\mathrm{sys}}$ between $Q$ and $A$ enters work accounting under the standard local master-equation convention~\cite{landi2021}; for unital noise at $\beta_b = 0$, $\sigma_b \propto I$ and $\beta_b\dot{Q}_b \equiv 0$). Universally across all faithful recovery channels, $\dot{\Sigma}_{\mathrm{EC}} \ge 0$, so the mathematical lower bound $\dot{\Sigma}_{\mathrm{tot}} := \dot{\Sigma}_{\mathrm{noise}} + \dot{\Sigma}_{\mathrm{EC}} \ge \dot{\Sigma}_{\mathrm{noise}}$ holds unconditionally. We refer to $\dot{\Sigma}$ strictly as entropy-production rate (converting to physical heat dissipation or cooling power $T_{\mathrm{cold}}\dot{\Sigma}$ only when a specific reservoir temperature is stated).

\section{Exact Mathematical Theorems}
\label{sec:theorems}

\subsection{Ancilla-Tracing Monotonicity and Quantum Jeffreys / Pauli Identities}

\begin{theorem}[Ancilla-Tracing Monotonicity and Local Reset / Pauli Identities]
\label{thm:jeffreys}
Let $\rho_{QA}$ be any full-rank joint state on $QA$ with reduced data state $\rho_Q = \Tr_A(\rho_{QA})$.
\begin{enumerate}
    \item \emph{(Ancilla-Tracing Lower Bound; cf.\ Ref.~\cite{horowitz2015}).} For any GKLS noise generator $\mathcal{L}_{\mathrm{noise}}$ acting exclusively on $Q$ with faithful invariant state $\sigma_{\mathrm{noise}}$ on $Q$ (so $\sigma_{\mathrm{noise}} \otimes \tau_A$ is invariant for $\mathcal{L}_{\mathrm{noise}}\otimes\id_A$ for any faithful $\tau_A$) and any recovery generator $\mathcal{L}_{\mathrm{EC}}$ with $\dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) \ge 0$,
    \begin{equation}
    \label{eq:ancilla_trace}
    \dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge \dot{\Sigma}_{\mathrm{noise}}(\rho_{QA}) \ge \dot{\Sigma}_{\mathrm{noise}}(\rho_Q),
    \end{equation}
    with exact excess $\dot{\Sigma}_{\mathrm{noise}}(\rho_{QA}) - \dot{\Sigma}_{\mathrm{noise}}(\rho_Q) = -\left.\frac{d}{dt}\right|_{t=0} I(Q:A)_t \ge 0$ along $\rho_{QA}(t) = (e^{t\mathcal{L}_{\mathrm{noise}}}\otimes\id_A)(\rho_{QA})$.
    \item \emph{(Local Reset Quantum Jeffreys Identity; cf.\ Ref.~\cite[Lemma~11]{capel2018}).} For single-qubit thermalizing reset noise $\mathcal{L}_{\mathrm{noise}} = \sum_{i=1}^N \gamma_i(\Phi_i - \id)$ with $\Phi_i(\rho_Q) = \sigma_i^{\mathrm{th}}\otimes\rho_{Q\setminus i}$ and full-rank single-qubit Gibbs state $\sigma_i^{\mathrm{th}} = e^{-\beta h_i}/Z_i$,
    \begin{equation}
    \label{eq:jeffreys}
    \dot{\Sigma}_{\mathrm{noise}}(\rho_Q) = \sum_{i=1}^N \gamma_i\Bigl[ D\bigl(\rho_Q \,\|\, \sigma_i^{\mathrm{th}}\otimes\rho_{Q\setminus i}\bigr) + D\bigl(\sigma_i^{\mathrm{th}}\otimes\rho_{Q\setminus i} \,\|\, \rho_Q\bigr) \Bigr].
    \end{equation}
    \item \emph{(Local Biased-Pauli Identity and Depolarizing Split).} For any local Pauli noise channel $\mathcal{L}_i^{\mathrm{Pauli}}(\rho_Q) = \sum_{\alpha\in\{X,Y,Z\}}\gamma_{i,\alpha}(\sigma_i^\alpha\rho_Q\sigma_i^\alpha - \rho_Q)$ ($\gamma_{i,\alpha} \ge 0$),
    \begin{equation}
    \label{eq:pauli_epr}
    \dot{\Sigma}_{\mathrm{noise}}^{\mathrm{Pauli}}(\rho_Q) = \sum_{i=1}^N \sum_{\alpha\in\{X,Y,Z\}} \gamma_{i,\alpha}\, D\bigl(\sigma_i^\alpha\rho_Q\sigma_i^\alpha \,\|\, \rho_Q\bigr).
    \end{equation}
    In the isotropic depolarizing limit ($\gamma_{i,X} = \gamma_{i,Y} = \gamma_{i,Z} = \gamma_i/4$, $\sigma_i^{\mathrm{th}} = I_i/2$), Eqs.~\eqref{eq:jeffreys} and~\eqref{eq:pauli_epr} coincide identically and split into a forward-divergence (entanglement) component plus a reverse-divergence component:
    \begin{equation}
    \label{eq:depol_split}
    \dot{\Sigma}_{\mathrm{noise}}^{\mathrm{dep}}(\rho_Q) = \sum_{i=1}^N \gamma_i \Bigl[ \underbrace{\ln 2 - S(i \mid Q\setminus i)}_{=\, D(\rho_Q \,\|\, \frac{I_i}{2}\otimes\rho_{Q\setminus i})} + D\!\left(\tfrac{I_i}{2}\otimes\rho_{Q\setminus i} \,\middle\|\, \rho_Q\right) \Bigr],
    \end{equation}
    where $S(i \mid Q\setminus i) := S(\rho_Q) - S(\rho_{Q\setminus i})$ is the quantum conditional von Neumann entropy.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Spohn's inequality gives $\dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) \ge 0$, hence $\dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge \dot{\Sigma}_{\mathrm{noise}}(\rho_{QA})$. Along $\rho_{QA}(t) = (e^{t\mathcal{L}_{\mathrm{noise}}}\otimes\id_A)(\rho_{QA})$, $\rho_A(t) = \rho_A(0)$ is stationary and $\rho_Q(t) = e^{t\mathcal{L}_{\mathrm{noise}}}(\rho_Q)$. With reference state $\sigma_{\mathrm{noise}}\otimes\tau_A$, the reference-logarithm term depends only on $\rho_Q$: $\Tr[(\mathcal{L}_{\mathrm{noise}}\otimes\id_A)(\rho_{QA})(\ln\sigma_{\mathrm{noise}}\otimes I_A + I_Q\otimes\ln\tau_A)] = \Tr[\mathcal{L}_{\mathrm{noise}}(\rho_Q)\ln\sigma_{\mathrm{noise}}]$ (since $\Tr_Q[\mathcal{L}_{\mathrm{noise}}(\cdot)] = 0$). Subtracting cancels this term identically, leaving
\[
\dot{\Sigma}_{\mathrm{noise}}(\rho_{QA}) - \dot{\Sigma}_{\mathrm{noise}}(\rho_Q) = \left.\frac{d}{dt}\right|_{t=0}\bigl[S(\rho_{QA}(t)) - S(\rho_Q(t)) - S(\rho_A(t))\bigr] = -\left.\frac{d}{dt}\right|_{t=0} I(Q:A)_t \ge 0,
\]
by strong subadditivity / quantum Data Processing~\cite{lieb1973} for the local CPTP semigroup $e^{t\mathcal{L}_{\mathrm{noise}}}\otimes\id_A$.

(2) Since $\Tr[(\rho_Q - \Phi_i(\rho_Q))(I_i \otimes \ln\rho_{Q\setminus i})] = \Tr_{-i}[(\rho_{Q\setminus i} - \rho_{Q\setminus i})\ln\rho_{Q\setminus i}] = 0$ identically, subtracting this zero term from $\dot{\Sigma}_i(\rho_Q) = \gamma_i\Tr[(\rho_Q - \Phi_i(\rho_Q))(\ln\rho_Q - \ln(\sigma_i^{\mathrm{th}}\otimes I_{-i}))]$ yields Eq.~\eqref{eq:jeffreys}. At $\sigma_i^{\mathrm{th}} = I_i/2$, $\ln\Phi_i(\rho_Q) = (-\ln 2)I + I_i\otimes\ln\rho_{Q\setminus i}$, so $D(\rho_Q\|\Phi_i(\rho_Q)) = \ln 2 - S(\rho_Q) + S(\rho_{Q\setminus i}) = \ln 2 - S(i\mid Q\setminus i)$.

(3) Each Pauli jump $\sigma_i^\alpha$ is self-adjoint and unitary, so $\mathcal{L}_i^{\mathrm{Pauli}}$ is unital ($\sigma_{\mathrm{noise}} \propto I$) and $\Tr[\sigma_i^\alpha\rho_Q\sigma_i^\alpha\ln(\sigma_i^\alpha\rho_Q\sigma_i^\alpha)] = \Tr[\rho_Q\ln\rho_Q]$, giving Eq.~\eqref{eq:pauli_epr}. For $\gamma_{i,\alpha} = \gamma_i/4$, the identity $\frac{1}{4}(\rho_Q + X_i\rho_Q X_i + Y_i\rho_Q Y_i + Z_i\rho_Q Z_i) = \frac{I_i}{2}\otimes\rho_{Q\setminus i}$ directly equates Eqs.~\eqref{eq:pauli_epr} and~\eqref{eq:depol_split}.
\end{proof}

\subsection{Quantum--Classical Thermodynamic Separations}

\begin{theorem}[Entanglement Floor, Non-Asymptotic Pauli Bound, and Amplitude-Damping Scaling]
\label{thm:separations}
Let $\mathcal{C} \subset (\mathbb{C}^2)^{\otimes N}$ be the codespace of an $[[N,K,d]]$ quantum error-correcting code ($K \ge 1$) with projector $\Pi_{\mathcal{C}}$.
\begin{enumerate}
    \item \emph{(Exact Forward-Divergence Entanglement Floor and $d=1 \to d=2$ Threshold).} For every separable (or classical) $N$-qubit state $\rho_{\mathrm{sep}}$, $S(i\mid Q\setminus i) \ge 0$ for all $i$~\cite{horodecki2005}, so the forward-divergence component of Eq.~\eqref{eq:depol_split} satisfies
    \begin{equation}
    \label{eq:sep_ceiling}
    \dot{\Sigma}_{\mathrm{ent}}(\rho_{\mathrm{sep}}) := \gamma\sum_{i=1}^N \bigl[\ln 2 - S(i\mid Q\setminus i)\bigr] \le N\gamma\ln 2.
    \end{equation}
    Conversely, for any $[[N,K,d \ge 2]]$ code and \emph{every} logical state $\rho_Q \in \mathcal{C}$ (pure, maximally mixed, or asymmetrically mixed), single-qubit Knill--Laflamme decoupling ($\rho_{Ri} = \rho_R \otimes \rho_i$) forces $S(i\mid Q\setminus i) = -S(\rho_i)$ and
    \begin{equation}
    \label{eq:kl_neg_entropy}
    \dot{\Sigma}_{\mathrm{ent}}(\rho_Q) = \gamma\sum_{i=1}^N \bigl[\ln 2 + S(\rho_i)\bigr],
    \end{equation}
    which, for strictly positive depolarizing rate $\gamma > 0$, attains the universal maximum $\dot{\Sigma}_{\mathrm{ent}}(\rho_Q) = 2N\gamma\ln 2$---strictly $2\times$ the separable ceiling~\eqref{eq:sep_ceiling}---if and only if every single-qubit marginal is maximally mixed ($\rho_i = I_i/2$ for all $i=1,\dots,N$; for stabilizer codes of distance $d \ge 2$, this holds if and only if the stabilizer group contains no weight-1 Pauli operators). For any full-rank noisy state $\rho_Q$ at trace distance $\frac{1}{2}\|\rho_Q - \rho_C\|_1 \le \varepsilon$ from $\mathcal{C}$ (with $\rho_i = I_i/2$ on $\mathcal{C}$), Winter's continuity bound~\cite{winter2016} yields
    \begin{equation}
    \label{eq:ent_continuity}
    \dot{\Sigma}_{\mathrm{ent}}(\rho_Q) \ge 2 N\gamma\ln 2 - N\gamma\Bigl[2\varepsilon\ln 2 + (1+\varepsilon)h_2\!\left(\tfrac{\varepsilon}{1+\varepsilon}\right)\Bigr]
    \end{equation}
    (nontrivial relative to the separable ceiling $N\gamma\ln 2$ for $\varepsilon \le 0.16177$; the unique positive root of $2\varepsilon\ln 2 + (1+\varepsilon)h_2(\frac{\varepsilon}{1+\varepsilon}) = \ln 2$ lies between $0.16177$ and $0.16178$), and under finite-temperature reset noise ($\sigma_i^{\mathrm{th}} = e^{-\beta\omega Z_i/2}/[2\cosh(\beta\omega/2)]$), $D(\rho_C \| \sigma_i^{\mathrm{th}}\otimes\rho_{C,-i}) = \ln 2 + \ln[2\cosh(\beta\omega/2)] \ge 2\ln 2$ (while $D(\sigma_i^{\mathrm{th}}\otimes\rho_{C,-i}\|\rho_C) = +\infty$ on rank-deficient $\rho_C$).
    \item \emph{(Exact Non-Asymptotic Pauli Data-Processing Bounds and Biased-Pauli Slope Ratio).} Let $\mathcal{C}$ be any stabilizer code with orthogonal syndrome-sector projectors $\{\Pi_s\}_{s=0}^{2^m - 1}$ ($\Pi_0 = \Pi_{\mathcal{C}}$), and for any full-rank state $\rho_Q$, let $p_C := \Tr[\Pi_0\rho_Q]$ and $p_{s(i,\alpha)} := \Tr[\Pi_{s(i,\alpha)}\rho_Q]$ denote the populations of the codespace and of the syndrome sector $s(i,\alpha)$ triggered by $\sigma_i^\alpha$ ($\sigma_i^\alpha \Pi_0 \sigma_i^\alpha = \Pi_{s(i,\alpha)}$). Then, \emph{unconditionally for all finite $p_C, p_{s(i,\alpha)} > 0$, arbitrary higher-weight support, and arbitrary syndrome degeneracy},
    \begin{equation}
    \label{eq:exact_dp_pauli}
    \dot{\Sigma}_{\mathrm{noise}}^{\mathrm{Pauli}}(\rho_Q) \ge \sum_{i=1}^N \sum_{\alpha\in\{X,Y,Z\}} \gamma_{i,\alpha}\, \bigl(p_C - p_{s(i,\alpha)}\bigr)\ln\frac{p_C}{p_{s(i,\alpha)}}.
    \end{equation}
    Moreover, whenever $\mathcal{C}$ is a weight-1-stabilizer-free $d \ge 2$ stabilizer code, every single-qubit Pauli $\sigma_i^\alpha$ anticommutes with at least one stabilizer check $S_{a(i,\alpha)} \in \mathcal{S}$ with defect probability $p_{a(i,\alpha)} := \Tr[\rho_Q\frac{I - S_{a(i,\alpha)}}{2}] \in (0, 1)$, yielding the \emph{uniform-in-$N$ binary-check lower bound} (requiring neither $p_C \ge 1/2$ nor symmetric sector populations):
    \begin{equation}
    \label{eq:exact_binary_check}
    \dot{\Sigma}_{\mathrm{noise}}^{\mathrm{Pauli}}(\rho_Q) \ge \sum_{i=1}^N \sum_{\alpha\in\{X,Y,Z\}} \gamma_{i,\alpha}\,\bigl(1 - 2 p_{a(i,\alpha)}\bigr)\ln\frac{1 - p_{a(i,\alpha)}}{p_{a(i,\alpha)}}.
    \end{equation}
    By strict convexity of $f(x) := (1-2x)\ln[(1-x)/x]$ on $(0,1)$ ($f''(x) = [x(1-x)]^{-2} > 0$), isotropic depolarizing noise ($\gamma_{i,\alpha} = \gamma/4$) obeys
    \begin{equation}
    \label{eq:binary_check_jensen}
    \dot{\Sigma}_{\mathrm{noise}}^{\mathrm{dep}}(\rho_Q) \ge \frac{3}{4} N\gamma\,\bigl(1 - 2\bar{p}_*\bigr)\ln\frac{1 - \bar{p}_*}{\bar{p}_*}, \qquad \bar{p}_* := \frac{1}{3N}\sum_{i=1}^N\sum_{\alpha\in\{X,Y,Z\}} p_{a(i,\alpha)},
    \end{equation}
    whose lower bound scales strictly extensively as $\Theta(N)$ (yielding $\dot{\Sigma}_{\mathrm{noise}}^{\mathrm{dep}}(\rho_Q) = \Omega(N)$) for all $N \to \infty$ at any fixed check defect density $\bar{p}_* < 1/2$, even when global codespace population $p_C \to 0$ exponentially. Regarding Eq.~\eqref{eq:exact_dp_pauli}:
    \begin{itemize}
        \item For a weight-1-stabilizer-free $d \ge 2$ stabilizer code, $s(i,\alpha) \ne 0$ for all $(i,\alpha)$. As a sufficient condition, Eq.~\eqref{eq:exact_dp_pauli} is saturated with equality whenever $\rho_Q$ is syndrome-block-isotropic ($\rho_Q = \sum_s (p_s/2^K)\Pi_s$) and every non-codespace Pauli-connected syndrome pair $\{s, s\oplus s(i,\alpha)\}$ ($s \ne 0, s\oplus s(i,\alpha) \ne 0$) carries equal population $p_s = p_{s\oplus s(i,\alpha)}$---realized, for example, on symmetric full-support states of the perfect $[[5,1,3]]$ code (where all $2^4 - 1 = 15$ nonzero syndromes are weight-1 with population $p_q/3$ and $p_C = 1 - 5p_q$). (When some Pauli rates vanish, non-isotropic states commuting with the active jumps can also achieve equality.) Outside perfect syndrome coverage (e.g., $[[7,1,3]]$ Steane, where $42$ of $63$ nonzero syndromes are weight-$\ge 2$), zeroing higher-weight sectors makes $D(\sigma_i^\alpha\rho_Q\sigma_i^\alpha\|\rho_Q) = +\infty$ whenever an active Pauli jump ($\gamma_{i,\alpha} > 0$) maps a populated sector into an empty one (in particular, under strictly positive isotropic depolarizing noise on any proper support), while non-uniform full-rank steady states (such as those in Suite~1 where higher-weight populations decay with weight) retain a small positive remainder (whereas a fine-tuned syndrome-isotropic state with uniform non-codespace population $p_s = b$ for all $s \ne 0$ can still saturate Eq.~\eqref{eq:exact_dp_pauli}). For a degenerate weight-1 syndrome of multiplicity $g_s$ (e.g., $g_s = 4$ in $[[4,2,2]]$, or weight-2 boundary stabilizers yielding $23/27$ distinct weight-1 syndromes in rotated $[[9,1,3]]$), symmetric populations $p_{s(i,\alpha)} = g_s p_q/3$ reduce the logarithm asymptotically by $\ln g_s$ (e.g., $-\frac{3}{4}\ln 4 \approx -1.0397$ per qubit in $[[4,2,2]]$, with finite-rate Table~\ref{tab:suite1} difference $1.0373$).
        \item For a classical $Z$-repetition memory, logical storage is restricted to states \emph{diagonal in the computational $Z$-basis} $\{|z\rangle\}_{z\in\{0,1\}^N}$ (incoherent mixtures near $\{|0^N\rangle, |1^N\rangle\}$, excluding coherent superpositions such as $|+\rangle_L$ where $Z_i|+\rangle_L = |-\rangle_L$). Consequently $[Z_i, \rho_{\mathrm{cl}}] = 0$ identically, so $D(Z_i\rho_{\mathrm{cl}}Z_i\|\rho_{\mathrm{cl}}) \equiv 0$, while $X_i$ and $Y_i$ map to the same bit-flip syndrome $s(i,X) = s(i,Y) \ne 0$ of population $p_{i,\mathrm{flip}}$. Now fix $N$ and compare any weight-1-stabilizer-free $d \ge 2$ quantum stabilizer code (so $s(i,\alpha) \ne 0$ for all $3N$ pairs $(i,\alpha)$) against an $N$-bit computational-$Z$-diagonal classical repetition memory under $Z$-biased Pauli noise $(\gamma_\perp, \gamma_\perp, \eta\gamma_\perp)$ with $\gamma_\perp > 0$ ($\Gamma_{\mathrm{tot}} = (\eta+2)\gamma_\perp$). Consider any one-parameter family ($p_q \to 0^+$ at fixed $N$) of full-rank states diagonal in a joint eigenbasis $\{|s,\ell\rangle\}$ of the checks and of a complete set of commuting logical Pauli operators (computational $Z$-basis for $\rho_{\mathrm{cl}}$) satisfying $p_C = 1 - O(p_q)$, first-order scaling $p_{s(i,\alpha),\ell} = c_{i,\alpha,\ell} p_q (1 + o(1))$ with $c_{i,\alpha,\ell} > 0$ bounded away from $0$ and $\infty$ for every \emph{nonzero} triggered weight-1 syndrome $s(i,\alpha) \ne 0$, and uniform adjacent-sector log-ratio regularity $|\ln(p_{s\oplus s(i,\alpha),\ell'}/p_{s,\ell})| = O(\ln(1/p_q))$ across all Pauli-connected eigenstates (automatically satisfied by Markovian syndrome-reset steady states with $p_s \asymp p_q^{w(s)}$). Then both lower and matching upper bounds converge to the exact fixed-$N$ asymptotic noise-dissipation slopes (distinct from recovery-inclusive $\dot{\Sigma}_{\mathrm{tot}}$):
        \begin{equation}
        \label{eq:biased_ratio}
        \frac{\lim_{p_q\to 0^+}\dot{\Sigma}_{\mathrm{noise}}^{\mathrm{QEC}}(\rho_Q)/[N\ln(1/p_q)]}{\lim_{p_q\to 0^+}\dot{\Sigma}_{\mathrm{noise}}^{\mathrm{cl},Z}(\rho_{\mathrm{cl}})/[N\ln(1/p_q)]} = \frac{\gamma_X + \gamma_Y + \gamma_Z}{\gamma_X + \gamma_Y} = 1 + \frac{\eta}{2},
        \end{equation}
        equaling $3/2$ at isotropic noise ($\eta=1$) and growing linearly with bias $\eta \gg 1$.
    \end{itemize}
    \item \emph{(Generalized Amplitude Damping: Exact Noisy-State Heat Floor, Joint Low-$T$ Classical Scaling, and $\omega=0$ Escape).} Under local generalized amplitude damping (GAD) on physical qubits of level splitting $\omega \ge 0$ at inverse temperature $\beta$ ($\mathcal{L}_i^{\mathrm{GAD}}(\rho) = \gamma_\downarrow\mathcal{D}[\sigma_i^-](\rho) + \gamma_\uparrow\mathcal{D}[\sigma_i^+](\rho)$, $\gamma_\uparrow/\gamma_\downarrow = e^{-\beta\omega}$), any state $\rho_Q$ with total excitation $w := \sum_{i=1}^N \langle |1\rangle\langle 1|_i\rangle$ and mean $\bar{n}_1 := w/N = \frac{1}{2} - \delta_1$ has exact reservoir heat contribution
    \begin{equation}
    \label{eq:gad_exact_noisy}
    -\beta\dot{Q}_{\mathrm{GAD}}(\rho_Q) = \beta\omega\Bigl[(\gamma_\downarrow + \gamma_\uparrow)w - N\gamma_\uparrow\Bigr] = N\beta\omega\Bigl[\frac{1}{2}(\gamma_\downarrow - \gamma_\uparrow) - \delta_1(\gamma_\downarrow + \gamma_\uparrow)\Bigr].
    \end{equation}
    This reservoir entropy flux is strictly positive whenever $\beta\omega > 0$ and $\bar{n}_1 > p_{\mathrm{th}} := (1 + e^{\beta\omega})^{-1}$, and scales as $\Theta(N\beta\omega)$ (physical heat current $-\dot{Q}_{\mathrm{GAD}} = \Theta(N\omega)$) whenever $\bar{n}_1 - p_{\mathrm{th}} \ge \delta_* > 0$ uniformly in $N$ at uniformly bounded positive total rate $\gamma_\downarrow + \gamma_\uparrow = \Theta(\gamma_0)$ (or under fixed-difference bosonic Ohmic normalization $\gamma_\downarrow - \gamma_\uparrow = \gamma_0$ with $\beta\omega$ bounded away from $0$, since $\gamma_\downarrow + \gamma_\uparrow = \gamma_0\coth(\beta\omega/2)$ diverges as $\beta\omega \to 0^+$; note $|\delta_1| \le \varepsilon$ for any state within trace distance $\varepsilon$ of a weight-1-stabilizer-free $d \ge 2$ stabilizer code, whose single-qubit marginals satisfy $\rho_i = I_i/2$). Under the bosonic Ohmic normalization ($\gamma_\downarrow - \gamma_\uparrow = \gamma_0$ fixed), the ideal-code entropy flux is $\frac{1}{2}N\gamma_0\beta\omega$; under the bounded-rate normalization ($\gamma_\downarrow + \gamma_\uparrow = \gamma_0$ fixed, used in Suite~2 below), $\gamma_\downarrow - \gamma_\uparrow = \gamma_0\tanh(\beta\omega/2)$ and the ideal-code entropy flux is $\frac{1}{2}N\gamma_0\beta\omega\tanh(\beta\omega/2)$. Converting Eq.~\eqref{eq:gad_exact_noisy} into a total noise entropy-production lower bound $\dot{\Sigma}_{\mathrm{GAD}}(\rho_Q) = \dot{S}_{\mathrm{GAD}}(\rho_Q) - \beta\dot{Q}_{\mathrm{GAD}}(\rho_Q) \ge -\beta\dot{Q}_{\mathrm{GAD}}(\rho_Q)$ requires the independent hypothesis $\dot{S}_{\mathrm{GAD}}(\rho_Q) \ge 0$ (verified on all quantum $[[5,1,3]]$, $[[7,1,3]]$ Steane, and unbiased DualRail parameter points in Suite~2, whereas unpinned ground-state-dominated Rep-5 at $\beta\omega = 12$ exhibits a small negative $\dot{S}_{\mathrm{GAD}} = -1.68\times 10^{-5}$ despite $p_C = 0.99991$, illustrating that high codespace fidelity alone does not enforce $\dot{S}_{\mathrm{GAD}} \ge 0$). In contrast to weight-1-stabilizer-free $d \ge 2$ quantum codes---whose maximally mixed single-qubit marginals force $w = N/2$ across every logical state (whereas appending fixed $|0\rangle$ ancilla qubits with weight-1 stabilizers does not)---an unbiased 50/50 constant-weight classical 1-bit code with $w = O(1)$ (e.g., DualRail $\{|10\cdots 0\rangle, |01\cdots 0\rangle\}$ with $w=1$, or distance-$d_X = 4$ DualRail-$d_4$ $\{|110\cdots 0\rangle, |00110\cdots 0\rangle\}$ with $w=2$) satisfies, in the joint low-temperature regime $\beta\omega \gg \ln N$ (where $N\gamma_\uparrow \propto N e^{-\beta\omega} \ll 1$ for idle $|0\rangle$ bits, or when idle padding bits are decoupled equilibrium spectators), a normalized heat current $(-\beta\dot{Q}_{\mathrm{GAD}})/(\gamma_0\beta\omega) = (-\dot{Q}_{\mathrm{GAD}})/(\gamma_0\omega) = w - o(1) = O(1)$ and reservoir entropy flux $-\beta\dot{Q}_{\mathrm{GAD}} = \Theta(\beta\omega)$, versus $\Theta(N)$ normalized heat current and $\Theta(N\beta\omega)$ entropy flux for the quantum code (an extensive $\Theta(N)$ ratio!). Similarly, ground-state $|0^N\rangle$ storage ($w=0$) has exponentially suppressed noise entropy flux $O(N\gamma_0\beta\omega e^{-\beta\omega})$. We emphasize that steady-state total EPR $\dot{\Sigma}_{\mathrm{tot}}$ additionally includes recovery dissipation $\dot{\Sigma}_{\mathrm{EC}}$: in global-syndrome reset models at fixed $\Delta_{\mathrm{cool}}$, reverse transitions into $2^{N-1}-1$ error states remain negligible only in the finite-$N$ window $2^N e^{-\Delta_{\mathrm{cool}}} \ll 1$ (e.g., $N = 5, 7$ at $\Delta_{\mathrm{cool}} = 12$ in Suite~2) and grow at larger $N$ unless $\Delta_{\mathrm{cool}}$ scales with $N$ or recovery acts locally. Setting $\omega = 0$ (degenerate physical qubits) removes Eq.~\eqref{eq:gad_exact_noisy} identically.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Concavity of conditional entropy implies $S(i\mid Q\setminus i) \ge 0$ for every separable state~\cite{horodecki2005}, giving Eq.~\eqref{eq:sep_ceiling}. For any $[[N,K,d \ge 2]]$ code and any logical state $\rho_Q \in \mathcal{C}$ (pure or mixed) with purification $|\Psi_{RQ}\rangle$, every weight-1 operator $E_i$ satisfies $\wt(E_i) = 1 < d$, so the Knill--Laflamme condition~\cite{knill1997} gives $\Pi_{\mathcal{C}} E_i \Pi_{\mathcal{C}} = c(E_i)\Pi_{\mathcal{C}}$ with $c(E_i) = \Tr[E_i\rho_i]$. Hence $\Tr[(O_R\otimes E_i)\rho_{Ri}] = c(E_i)\Tr[O_R\rho_R] = \Tr[O_R\rho_R]\Tr[E_i\rho_i]$ for all $O_R$, proving $\rho_{Ri} = \rho_R \otimes \rho_i$. Purity of $|\Psi_{RQ}\rangle$ then yields $S(\rho_{Q\setminus i}) = S(\rho_{Ri}) = S(\rho_R) + S(\rho_i) = S(\rho_Q) + S(\rho_i)$, so $S(i\mid Q\setminus i) = -S(\rho_i)$, giving Eq.~\eqref{eq:kl_neg_entropy}. In a $d \ge 2$ stabilizer code, $\Pi_{\mathcal{C}}\sigma_i^\alpha\Pi_{\mathcal{C}} = c_{i,\alpha}\Pi_{\mathcal{C}}$ with $c_{i,\alpha} = 0$ unless $\pm\sigma_i^\alpha \in \mathcal{S}$; thus $\rho_i = I_i/2$ ($S(\rho_i) = \ln 2$) for all $i$ if and only if $\mathcal{S}$ contains no weight-1 Pauli operators. Equation~\eqref{eq:ent_continuity} follows directly from Winter's tight conditional-entropy continuity theorem~\cite{winter2016} ($|S(i\mid Q\setminus i)_{\rho_Q} - S(i\mid Q\setminus i)_{\rho_C}| \le 2\varepsilon\ln 2 + (1+\varepsilon)h_2(\frac{\varepsilon}{1+\varepsilon})$ for $\dim\mathcal{H}_i = 2$), and the finite-$\beta$ reset formula follows by evaluating $\Tr[\rho_C \ln(\sigma_i^{\mathrm{th}}\otimes I_{-i})] = -\ln[2\cosh(\beta\omega/2)]$.

(2) Consider the classical-outcome syndrome measurement CPTP map $\mathcal{E}_{\mathrm{sec}}(\rho) =$ $\sum_{s=0}^{2^m - 1} \Tr[\Pi_s \rho]\,|s\rangle\langle s|$ onto orthogonal classical flags $\{|s\rangle\}$. Because conjugation by any Pauli $\sigma_i^\alpha$ permutes syndrome sectors ($\sigma_i^\alpha \Pi_s \sigma_i^\alpha = \Pi_{s \oplus s(i,\alpha)}$), applying the quantum Data Processing Inequality to each term of Eq.~\eqref{eq:pauli_epr} gives
\begin{align*}
D(\sigma_i^\alpha\rho_Q\sigma_i^\alpha \|\rho_Q) &\ge D\bigl(\mathcal{E}_{\mathrm{sec}}(\sigma_i^\alpha\rho_Q\sigma_i^\alpha)\,\|\,\mathcal{E}_{\mathrm{sec}}(\rho_Q)\bigr) \\
&= \sum_{s=0}^{2^m - 1} p_{s \oplus s(i,\alpha)} \ln\frac{p_{s \oplus s(i,\alpha)}}{p_s} = \frac{1}{2}\sum_{s=0}^{2^m - 1} (p_s - p_{s \oplus s(i,\alpha)})\ln\frac{p_s}{p_{s \oplus s(i,\alpha)}}.
\end{align*}
Every summand $(a-b)\ln(a/b) \ge 0$ is non-negative; keeping strictly the unordered pair $\{0, s(i,\alpha)\}$ (which appears twice in the full sum when $s(i,\alpha) \ne 0$, canceling the factor $1/2$, and vanishes identically when $s(i,\alpha) = 0$) yields Eq.~\eqref{eq:exact_dp_pauli} unconditionally. Whenever $\rho_Q = \sum_s (p_s/2^K)\Pi_s$ is syndrome-block-isotropic (so $\mathcal{E}_{\mathrm{sec}}$ preserves relative entropy identically) and $p_s = p_{s\oplus s(i,\alpha)}$ on all non-codespace pairs ($s, s\oplus s(i,\alpha) \ne 0$), every dropped term vanishes and equality holds. For Eq.~\eqref{eq:exact_binary_check}, any single-qubit Pauli $\sigma_i^\alpha$ on a weight-1-stabilizer-free $d \ge 2$ stabilizer code must anticommute with at least one stabilizer check $S_{a(i,\alpha)} \in \mathcal{S}$ (otherwise $\sigma_i^\alpha$ would commute with all of $\mathcal{S}$ and be either a weight-1 stabilizer or a weight-1 logical operator, contradicting the hypotheses). Applying Data Processing to the binary classical-outcome check measurement $\mathcal{E}_a(\rho) = (1 - p_a)|0\rangle\langle 0| + p_a|1\rangle\langle 1|$ swaps $(1-p_a, p_a) \mapsto (p_a, 1-p_a)$ under $\sigma_i^\alpha$-conjugation, giving $D(\sigma_i^\alpha\rho_Q\sigma_i^\alpha\|\rho_Q) \ge (1 - 2p_a)\ln[(1-p_a)/p_a]$ and Eq.~\eqref{eq:exact_binary_check}; direct differentiation of $f(x) = (1-2x)\ln[(1-x)/x]$ gives $f'(x) = -2\ln[(1-x)/x] - (1-2x)/[x(1-x)]$ and $f''(x) = [2x(1-x) + 2x(1-x) + (1-2x)^2]/[x(1-x)]^2 = [x(1-x)]^{-2} > 0$, so Jensen's inequality gives Eq.~\eqref{eq:binary_check_jensen}. Finally, under the stated eigenbasis and adjacent-sector regularity hypotheses for Eq.~\eqref{eq:biased_ratio}, expanding $D(\sigma_i^\alpha\rho_Q\sigma_i^\alpha\|\rho_Q)$ in the $\{|s,\ell\rangle\}$ basis separates codespace transitions $\{0, s(i,\alpha)\}$, which contribute $\sum_\ell (p_{0,\ell} - p_{s(i,\alpha),\ell'})\ln(p_{0,\ell}/p_{s(i,\alpha),\ell'}) = \ln(1/p_q) + O(1)$ whenever $s(i,\alpha) \ne 0$ (and $0$ when $s(i,\alpha) = 0$ and $[\sigma_i^\alpha,\rho]=0$), from non-codespace transitions ($s \ne 0, s\oplus s(i,\alpha) \ne 0$), whose total probability mass is $\le 2(1 - p_C) = O(p_q)$ times the $O(\ln(1/p_q))$ log-ratio bound, hence $O(p_q\ln(1/p_q)) = o(1)$. Dividing by $N\ln(1/p_q)$ and taking $p_q \to 0^+$ yields exact limits $\gamma_X + \gamma_Y + \gamma_Z$ (quantum) and $\gamma_X + \gamma_Y$ (computational-$Z$-diagonal classical), proving Eq.~\eqref{eq:biased_ratio}.

(3) Direct trace evaluation of $-\beta\dot{Q}_{\mathrm{GAD}}(\rho_Q) = \beta\omega\sum_{i=1}^N (\gamma_\downarrow\langle |1\rangle\langle 1|_i\rangle - \gamma_\uparrow\langle |0\rangle\langle 0|_i\rangle)$ with $\sum_i \langle |1\rangle\langle 1|_i\rangle = w$ and $\sum_i \langle |0\rangle\langle 0|_i\rangle = N - w$ immediately yields Eq.~\eqref{eq:gad_exact_noisy}.
\end{proof}

\begin{remark}[Per-Round Syndrome Erasure vs.\ Continuous-Time Irreversibility Rate]
In discrete-round QEC~\cite{czartowski2026}, the exact per-round syndrome-register Shannon entropy $H(S) = -\sum_s P(s)\ln P(s)$ (for a single-error distribution with non-codespace probability $1 - p_C = N p_1$, $H(S) = h_2(N p_1) + O(N p_1 \ln M_{\mathrm{eff}}) = O(N p_1\ln(1/p_1))$, whose leading vanishing scaling is illustrated per qubit by the binary-event proxy $h_2(p_1)$ in Fig.~\ref{fig:depol_biased}b without the multi-syndrome multiplicity offset) vanishes as $p_{\mathrm{round}} \to 0$. When normalized to a common time step $\Delta t$ with $p_{\mathrm{round}} \sim \gamma\Delta t$, the per-qubit syndrome-erasure \emph{rate} $H(S)/(N\Delta t) = \Theta(\gamma\ln(1/(\gamma\Delta t)))$ also diverges logarithmically as $\Delta t \to 0$, reconciling discrete and continuous-time pictures under matched time normalization while revealing the $(1 + \eta/2)\times$ quantum-over-classical rate slope penalty in Eq.~\eqref{eq:biased_ratio}.
\end{remark}

\subsection{Finite-Temperature Davies MLSI/CLSI Hardware-Plus-Information Trade-Off}

\begin{theorem}[Finite-$T$ Davies Hardware--Information Trade-Off and Active-Patch Bound]
\label{thm:mlsi}
Let $H_0 = -\sum_{a=1}^M J_a S_a$ be a local commuting stabilizer Hamiltonian on $Q$ coupled to a thermal Davies bath $\mathcal{L}_{\beta,Q}$ at inverse temperature $\beta > 0$ with unique Gibbs state $\rho_{\mathrm{th}} = e^{-\beta H_0}/Z_\beta$, alongside recovery $\mathcal{L}_{\mathrm{EC}}$ on $QA$ with $\dot{\Sigma}_{\mathrm{EC}} \ge 0$.
\begin{enumerate}
    \item \emph{(Hardware-Plus-Information-Loss Trade-Off via Conditional CLSI).} If $\mathcal{L}_{\beta,Q}$ satisfies a Complete Modified Logarithmic Sobolev Inequality (CLSI) with constant $\alpha_{\mathrm{CLSI}}(\beta) > 0$~\cite{gao2022} (while finite-dimensional GNS-symmetric semigroups possess positive CLSI constants~\cite{gao2022}, system-size uniformity is an explicit conditional hypothesis not implied by ordinary MLSI alone), then for any full-rank joint state $\rho_{RQA}$ storing coherent information $I_c(R\rangle Q) := S(\rho_Q) - S(\rho_{RQ})$,
    \begin{align}
    \label{eq:clsi_bound}
    \dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) + \left(-\left.\frac{d}{dt}\right|_{\mathrm{noise}} I(R:QA)\right) &= \dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) + \dot{\Sigma}_{\beta,Q}(\rho_{RQA}) \nonumber\\
    &\ge \dot{\Sigma}_{\beta,Q}(\rho_{RQA}) \ge \dot{\Sigma}_{\beta,Q}(\rho_{RQ}) \nonumber\\
    &\ge 2\alpha_{\mathrm{CLSI}}(\beta)\,D(\rho_{RQ}\|\rho_R\otimes\rho_{\mathrm{th}}) \nonumber\\
    &= 2\alpha_{\mathrm{CLSI}}(\beta)\bigl[I(R:Q) + D(\rho_Q\|\rho_{\mathrm{th}})\bigr] \nonumber\\
    &\ge 2\alpha_{\mathrm{CLSI}}(\beta)\bigl[2 I_c(R\rangle Q) + D(\rho_Q\|\rho_{\mathrm{th}})\bigr].
    \end{align}
    Note that hardware stationarity ($\frac{d}{dt}\rho_{QA} = 0$) does not imply stationarity of reference correlations; rather, whenever reference correlation loss under noise is suppressed ($-\frac{d}{dt}|_{\mathrm{noise}} I(R:QA) \approx 0$), hardware dissipation $\dot{\Sigma}_{\mathrm{tot}}(\rho_{QA})$ alone must pay the right-hand side, and otherwise $I(R:QA)$ decays at a strictly lower-bounded rate.
    \item \emph{(Active-Patch-Invariant Cooled-Stabilizer Floor via Ordinary MLSI).} If $\mathcal{L}_{\beta,Q}$ satisfies an ordinary MLSI with constant $\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q}) > 0$, then for any nonempty measured stabilizer subset $\mathcal{A}$ ($M_{\mathrm{act}} = |\mathcal{A}| > 0$),
    \begin{equation}
    \label{eq:mlsi_general}
    \dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge \dot{\Sigma}_{\beta,Q}(\rho_Q) \ge 2\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q})\,D(\rho_Q\|\rho_{\mathrm{th}}) \ge 2\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q})\,D_{\mathrm{KL}}\!\bigl(P_\rho^{\mathcal{A}} \,\|\, P_{\mathrm{th}}^{\mathcal{A}}\bigr).
    \end{equation}
    Whenever the Hamiltonian terms $\{S_a\}_{a=1}^M$ in $H_0$ are multiplicatively independent (zero global parity constraints inside $H_0$---exact for open-boundary surface codes, $[[5,1,3]]$, and $[[7,1,3]]$ Steane), $P_{\mathrm{th}}^{\mathcal{A}}$ factorizes identically with marginals $p_{\mathrm{th}}^{(a)} = (1 + e^{2\beta J_a})^{-1}$, giving
    \begin{equation}
    \label{eq:mlsi_kl}
    \dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge 2\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q})\sum_{a\in\mathcal{A}} d_{\mathrm{KL}}\!\bigl(p_a \,\|\, p_{\mathrm{th}}^{(a)}\bigr) \ge 2\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q})\,M_{\mathrm{act}}\,d_{\mathrm{KL}}(\bar{p} \,\|\, p_{\mathrm{th}})
    \end{equation}
    (the last inequality for uniform $J_a = J$, where $p_a = \Tr[\rho_Q\frac{I-S_a}{2}]$ and $\bar{p} = M_{\mathrm{act}}^{-1}\sum_{a\in\mathcal{A}} p_a$).
    \item \emph{(Active-Subsystem Spectator Invariance and Passive Exponential Contraction).} Appending an arbitrary decoupled spectator subsystem $Q_{\mathrm{spec}}$ in its Gibbs equilibrium state $\rho_{\mathrm{th}}^{\mathrm{spec}}$ leaves both $\dot{\Sigma}_{\beta}(\rho_Q \otimes \rho_{\mathrm{th}}^{\mathrm{spec}}) = \dot{\Sigma}_{\beta,Q}(\rho_Q)$ and $D(\rho_Q\otimes\rho_{\mathrm{th}}^{\mathrm{spec}}\|\rho_{\mathrm{th}}\otimes\rho_{\mathrm{th}}^{\mathrm{spec}}) = D(\rho_Q\|\rho_{\mathrm{th}})$ identically unchanged, so Eq.~\eqref{eq:clsi_bound} remains identically invariant when stated with the active-patch complete constant $\alpha_{\mathrm{CLSI}}(\mathcal{L}_{\beta,Q})$, and Eqs.~\eqref{eq:mlsi_general}--\eqref{eq:mlsi_kl} remain identically invariant when stated with the active-patch ordinary constant $\alpha_{\mathrm{MLSI}}(\mathcal{L}_{\beta,Q})$ (avoiding artificial dilution by an arbitrarily slow spectator bath). Under purely passive evolution ($\mathcal{L}_{\mathrm{EC}} = 0$ and $H_{\mathrm{sys}} = H_0$ commuting with $\rho_{\mathrm{th}}$), Gr\"onwall's lemma gives ordinary-MLSI contraction $D(\rho_Q(t)\|\rho_{\mathrm{th}}) \le D(\rho_Q(0)\|\rho_{\mathrm{th}})\,e^{-2\alpha_{\mathrm{MLSI}}(\beta)t}$ (where $D(\rho_Q(0)\|\rho_{\mathrm{th}}) \le N\ln 2 + 2\beta\|H_0\| = O(N)$ for bounded-strength local lattice Hamiltonians), and conditionally under uniform CLSI gives $I_c(R\rangle Q(t)) \le \frac{1}{2}D(\rho_{RQ}(0)\|\rho_R\otimes\rho_{\mathrm{th}})\,e^{-2\alpha_{\mathrm{CLSI}}(\beta)t}$ (limiting retention above any fixed threshold $I_* > 0$ to $t \le \frac{1}{2\alpha_{\mathrm{CLSI}}(\beta)}\ln[D_0/(2I_*)] = O(\ln N)$ when $D_0 = O(N)$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Applying Theorem~\ref{thm:jeffreys}(1) to the noise generator $\id_R\otimes\mathcal{L}_{\beta,Q}\otimes\id_A$ with $R$ treated as part of the ancilla yields $\dot{\Sigma}_{\beta,Q}(\rho_{RQA}) = \dot{\Sigma}_{\beta,Q}(\rho_{QA}) + (-\left.\frac{d}{dt}\right|_{\mathrm{noise}} I(R:QA))$. Adding $\dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) \ge 0$ to both sides gives the exact identity $\dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) + (-\left.\frac{d}{dt}\right|_{\mathrm{noise}} I(R:QA)) = \dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) + \dot{\Sigma}_{\beta,Q}(\rho_{RQA})$. (By contrast, the full joint total entropy production satisfies $\dot{\Sigma}_{\mathrm{tot}}(\rho_{RQA}) = \dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) - \left.\frac{d}{dt}\right|_{\mathrm{noise}} I(R:QA) - \left.\frac{d}{dt}\right|_{\mathrm{EC}} I(R:QA)$ because recovery $\mathcal{L}_{\mathrm{EC}}$ on $QA$ can itself decrease $I(R:QA)$.) Dropping $\dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) \ge 0$ and applying Theorem~\ref{thm:jeffreys}(1) again to trace out $A$ gives $\dot{\Sigma}_{\beta,Q}(\rho_{RQA}) \ge \dot{\Sigma}_{\beta,Q}(\rho_{RQ})$. Applying the conditional CLSI inequality, expanding $D(\rho_{RQ}\|\rho_R\otimes\rho_{\mathrm{th}}) = I(R:Q) + D(\rho_Q\|\rho_{\mathrm{th}})$, and invoking Araki--Lieb~\cite{araki1970} ($S(\rho_R) \ge S(\rho_Q) - S(\rho_{RQ}) = I_c(R\rangle Q) \implies I(R:Q) \ge 2 I_c(R\rangle Q)$) completes Part~(1).

(2) Data Processing for projective syndrome measurement $\mathcal{M}_{\mathcal{A}}$ gives Eq.~\eqref{eq:mlsi_general}. When $\{S_a\}_{a=1}^M$ in $H_0$ are multiplicatively independent, the full Gibbs distribution over $\{0,1\}^M$ and its marginal $P_{\mathrm{th}}^{\mathcal{A}}$ factorize identically; superadditivity of KL divergence against a product distribution ($D_{\mathrm{KL}}(P_\rho^{\mathcal{A}}\|P_{\mathrm{th}}^{\mathcal{A}}) = \sum_{a\in\mathcal{A}} d_{\mathrm{KL}}(p_a\|p_{\mathrm{th}}^{(a)}) + I_{\mathrm{TC}}(P_\rho^{\mathcal{A}})$ with multi-information $I_{\mathrm{TC}} \ge 0$) plus Jensen's inequality gives Eq.~\eqref{eq:mlsi_kl}.

(3) Additivity of $\dot{\Sigma}_\beta$ and $D(\cdot\|\rho_{\mathrm{th}})$ on tensor products with vanishing equilibrium-spectator terms leaves the active-patch inequality invariant. When $\mathcal{L}_{\mathrm{EC}} = 0$ and $[H_{\mathrm{sys}}, \rho_{\mathrm{th}}] = 0$, $\frac{d}{dt}D(\rho_{RQ}(t)\|\rho_R\otimes\rho_{\mathrm{th}}) = -\dot{\Sigma}_{\beta,Q}(\rho_{RQ}(t)) \le -2\alpha_{\mathrm{CLSI}}(\beta)D$, yielding exponential contraction via Gr\"onwall's lemma.
\end{proof}

\subsection{Autonomous Syndrome-Reset Cooling Overhead and Conditional 2D Scaling}

\begin{theorem}[Autonomous Syndrome-Reset Overhead and Conditional 2D Scaling]
\label{thm:cooling_scaling}
\begin{enumerate}
    \item \emph{(Resolved Classical-Population Global-Syndrome and Local Per-Check Cooling Overhead).} Consider first a closed classical syndrome-population Markov model (equivalently, a quantum syndrome-reset model on syndrome-block-isotropic states with identical conditional logical states across sectors, and a lower bound on full quantum $\dot{\Sigma}_{\mathrm{EC}}$ by data processing onto syndrome populations whenever conditional logical states differ across sectors) in which autonomous recovery drives mutually exclusive error-sector populations $p_\alpha$ ($\alpha = 1,\dots,r$) directly back to codespace population $p_C$ at forward rate $\Gamma_+$ and detailed-balance reverse rate $\Gamma_- = \Gamma_+ e^{-\Delta_{\mathrm{cool}}}$ ($\Delta_{\mathrm{cool}} = \beta_{\mathrm{cool}}\omega_{\mathrm{cool}} > 0$). Positive steady-state recovery current $J_\alpha = \Gamma_+ p_\alpha - \Gamma_- p_C > 0$ strictly requires
    \begin{equation}
    \label{eq:affinity_cond}
    \Delta_{\mathrm{cool}} > \ln\frac{p_C}{p_\alpha} \quad \Longleftrightarrow \quad p_\alpha > p_C e^{-\Delta_{\mathrm{cool}}},
    \end{equation}
    and incurs classical-population recovery entropy production
    \begin{equation}
    \label{eq:cooling_overhead}
    \dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}} = \sum_\alpha J_\alpha \left(\Delta_{\mathrm{cool}} - \ln\frac{p_C}{p_\alpha}\right) \ge 0
    \end{equation}
    (satisfying the exact quantum decomposition
    \[\dot{\Sigma}_{\mathrm{EC}}(\rho_Q) \ge \dot{\Sigma}_{\mathrm{EC}}(\mathcal{P}(\rho_Q)) = \dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}} + \sum_\alpha \bigl[\Gamma_+ p_\alpha D(\tau_\alpha\|\tau_0) + \Gamma_- p_C D(\tau_0\|\tau_\alpha)\bigr] \ge \dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}}\]
    for any full-rank $\rho_Q$ under paired quantum syndrome-reset jumps $L_\alpha^+ = \sqrt{\Gamma_+}\sum_\ell |0,\ell\rangle\langle \alpha,\ell|$ and $L_\alpha^- = \sqrt{\Gamma_-}\sum_\ell |\alpha,\ell\rangle\langle 0,\ell|$, where $\mathcal{P}(\rho) = \sum_s \Pi_s \rho \Pi_s$ is syndrome pinching and $\tau_s$ is the normalized conditional logical state on sector $s$, with strict excess whenever sector coherence contracts or $\tau_\alpha \ne \tau_0$, as in non-unital GAD). Approaching the reversible threshold $\Delta_{\mathrm{cool}} \to \ln(p_C/p_\alpha)^+$ at fixed nonzero noise current requires diverging forward rate $\Gamma_+ \to \infty$ (since $J_\alpha \to 0$ at fixed $\Gamma_+$); under steady-state flux balance $J_\alpha = J_{\mathrm{noise},\alpha}$ against \emph{unital} (symmetric-rate, zero-bath-affinity) noise in the truncated single-error population model, total population dissipation satisfies $\dot{\Sigma}_{\mathrm{tot}}^{\mathrm{pop}} = \sum_\alpha J_\alpha \Delta_{\mathrm{cool}}$ (linear overcooling excess for $\Delta_{\mathrm{cool}} \gg \ln(p_C/p_\alpha)$). Moreover, summing $p_\alpha > p_C e^{-\Delta_{\mathrm{cool}}}$ over the $r$ resolved sectors carrying strictly positive recovery current ($J_\alpha > 0$) gives $1 \ge p_C + \sum_{\alpha=1}^r p_\alpha > p_C(1 + r e^{-\Delta_{\mathrm{cool}}})$, proving that maintaining $p_C \ge 1/2$ in a global-syndrome architecture strictly requires $r < e^{\Delta_{\mathrm{cool}}}$, so fixed finite $\Delta_{\mathrm{cool}}$ bounds the number of actively cooled sectors $r$. By contrast, in a \emph{local per-check} cooling architecture acting independently on each stabilizer check $S_a$ (defect probability $p_a \in (0, 1/2)$), positive local cooling current $J_a = \Gamma_+ p_a - \Gamma_- (1 - p_a) > 0$ requires
    \begin{equation}
    \label{eq:local_affinity_cond}
    \Delta_{\mathrm{cool}} > \ln\frac{1 - p_a}{p_a} \quad \Longleftrightarrow \quad p_a > \frac{1}{1 + e^{\Delta_{\mathrm{cool}}}},
    \end{equation}
    which imposes no global normalization cap as system size $N \to \infty$ (allowing every check to remain below any threshold $p_c \in ((1+e^{\Delta_{\mathrm{cool}}})^{-1}, 1/2)$ uniformly in $N$ even while global $p_C \to 0$).
    \item \emph{(Conditional Two-Dimensional Distance--Lifetime--Power Scaling).} Consider an open-boundary 2D rotated surface code of distance $d$ ($N_{\mathrm{act}} = d^2$ qubits, $M_{\mathrm{act}} = d^2 - 1$ independent checks) operating in the sub-threshold regime with check-assigned mean defect density $\bar{p}_* := (3d^2)^{-1}\sum_{i,\alpha} p_{a(i,\alpha)} < p_c < 1/2$, whose logical failure rate obeys the conditional sub-threshold lower bound $\Gamma_L = \tau_L^{-1} \ge c_1 \gamma (\bar{p}_* / p_c)^{(d+1)/2}$ ($c_1 > 0$). Under local isotropic depolarizing noise at rate $\gamma$, the uniform-in-$N$ binary-check bound~\eqref{eq:binary_check_jensen} holds for all $d$ without requiring $p_C \ge 1/2$ or symmetric sector populations:
    \begin{equation}
    \label{eq:2d_depol_tradeoff}
    \dot{\Sigma}_{\mathrm{tot}}^{\mathrm{dep}} \ge \frac{3}{4}d^2\gamma\,\bigl(1 - 2\bar{p}_*\bigr)\ln\frac{1 - \bar{p}_*}{\bar{p}_*}.
    \end{equation}
    Separately, under a finite-$T$ thermal Davies bath with uniform ordinary $\alpha_{\mathrm{MLSI}}(\beta) > 0$ and mean check defect density $\bar{p} < p_{\mathrm{th}}$, Eq.~\eqref{eq:mlsi_kl} gives $\dot{\Sigma}_{\mathrm{tot}}^{\mathrm{Davies}} \ge 2\alpha_{\mathrm{MLSI}}(\beta)(d^2 - 1)d_{\mathrm{KL}}(\bar{p}\|p_{\mathrm{th}})$.
    Inverting $\tau_L^{-1} \ge c_1\gamma(\bar{p}_*/p_c)^{(d+1)/2}$ yields $(d+1)\ln(p_c/\bar{p}_*) \ge 2\ln(c_1\gamma\tau_L)$, cleanly separating two regimes at large target lifetime $\tau_L \gg \gamma^{-1}$:
    \begin{itemize}
        \item \emph{(a) Fixed hardware check-defect floor $\bar{p}_* \ge p_{\min}$ (distance scaling):} Since $p_{\min} \le \bar{p}_* < p_c < 1/2$ and $f(x) := (1-2x)\ln[(1-x)/x]$ is strictly decreasing on $(0, 1/2)$, we have both $d + 1 \ge 2\ln(c_1\gamma\tau_L)/\ln(p_c/p_{\min})$ and $f(\bar{p}_*) \ge f(p_c) > 0$, forcing quadratic scaling in $\ln(\gamma\tau_L)$:
        \begin{equation}
        \label{eq:2d_quad}
        \dot{\Sigma}_{\mathrm{tot}}^{\mathrm{dep}} \ge \frac{3}{4}d^2\gamma f(p_c) = \Omega\!\left(\gamma\,\frac{(1 - 2 p_c)\ln[(1 - p_c)/p_c]}{[\ln(p_c/p_{\min})]^2}\,[\ln(c_1\gamma\tau_L)]^2\right),
        \end{equation}
        reflecting the 2D Bravyi--Poulin--Terhal area law $N_{\mathrm{act}} = \Omega(d^2)$~\cite{bravyi2010} (where $\frac{3}{4}f(p_c)$ is the coefficient of $\gamma d^2$, giving asymptotic constant $3f(p_c)/[\ln(p_c/p_{\min})]^2$ on $\gamma[\ln(c_1\gamma\tau_L)]^2$ for fixed $p_{\min} < p_c < 1/2$ as $\tau_L \to \infty$). In particular, within the local per-check cooling architecture of Part~(1) (in syndrome coordinates; geometric locality of the corresponding lattice recovery jumps requires a separate architectural analysis) at any fixed finite $\Delta_{\mathrm{cool}} > \ln[(1-p_c)/p_c]$, Eq.~\eqref{eq:local_affinity_cond} enforces $\bar{p}_* > (1 + e^{\Delta_{\mathrm{cool}}})^{-1} =: p_{\min}$ uniformly for all $d$, requiring the quadratic $[\ln(\gamma\tau_L)]^2$ lower bound~\eqref{eq:2d_quad} under the stated logical-failure hypothesis without any global normalization obstruction.
        \item \emph{(b) Unconstrained $\bar{p}_* \to 0^+$ at fixed $d \ge 3$:} $\ln(p_c/\bar{p}_*) \ge \frac{2}{d+1}\ln(c_1\gamma\tau_L)$ yields linear scaling $\dot{\Sigma}_{\mathrm{tot}}^{\mathrm{dep}} = \Omega(\gamma\frac{d^2}{d+1}\ln(c_1\gamma\tau_L))$, which within local per-check cooling~\eqref{eq:local_affinity_cond} requires a diverging cooling affinity $\Delta_{\mathrm{cool}} = \beta_{\mathrm{cool}}\omega_{\mathrm{cool}} > \ln[(1-\bar{p}_*)/\bar{p}_*] \ge \frac{2}{d+1}\ln(c_1\gamma\tau_L) - O(1)$ (via either decreasing pump temperature or increasing pump energy gap).
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For each resolved classical transition $\alpha \leftrightarrow 0$, $\dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}} = \sum_\alpha (\Gamma_+ p_\alpha - \Gamma_- p_C)\ln\frac{\Gamma_+ p_\alpha}{\Gamma_- p_C} = \sum_\alpha J_\alpha(\Delta_{\mathrm{cool}} - \ln(p_C/p_\alpha))$, requiring $\Delta_{\mathrm{cool}} > \ln(p_C/p_\alpha)$ whenever $J_\alpha > 0$. For the paired quantum recovery generator $\mathcal{L}_{\mathrm{EC}} = \sum_{\alpha=1}^r (\mathcal{D}[L_\alpha^+] + \mathcal{D}[L_\alpha^-])$ with $L_\alpha^+ = \sqrt{\Gamma_+} V_\alpha^\dagger$ and $L_\alpha^- = \sqrt{\Gamma_-} V_\alpha$ ($V_\alpha = \sum_\ell |\alpha,\ell\rangle\langle 0,\ell|$), let $\Pi_{\mathrm{rem}} := I_Q - \Pi_0 - \sum_{\alpha=1}^r \Pi_\alpha$ project onto any untouched syndrome sectors ($L_\alpha^\pm\Pi_{\mathrm{rem}} = 0$). Then the full-rank (faithful) state $\sigma_{\mathrm{EC}} = Z_{\mathrm{EC}}^{-1}(\Pi_0 + e^{-\Delta_{\mathrm{cool}}}\sum_{\alpha=1}^r \Pi_\alpha + \Pi_{\mathrm{rem}})$ satisfies $\mathcal{L}_{\mathrm{EC}}(\sigma_{\mathrm{EC}}) = 0$ and $\mathcal{P}(\sigma_{\mathrm{EC}}) = \sigma_{\mathrm{EC}}$ on the entire Hilbert space $\mathcal{H}_Q$, with untouched sectors contributing identically zero to $\mathcal{L}_{\mathrm{EC}}(\mathcal{P}(\rho_Q))$ and $\dot{\Sigma}_{\mathrm{EC}}(\mathcal{P}(\rho_Q))$. Because $L_\alpha^\pm$ map syndrome sectors covariantly, the semigroup $e^{t\mathcal{L}_{\mathrm{EC}}}$ commutes with syndrome pinching $\mathcal{P}(\rho) = \sum_s \Pi_s \rho \Pi_s$, yielding the finite exact decomposition $D(\rho(t)\|\sigma_{\mathrm{EC}}) = D(\rho(t)\|\mathcal{P}(\rho(t))) + D(\mathcal{P}(\rho(t))\|\sigma_{\mathrm{EC}})$ for all $t \ge 0$. By Data Processing under $e^{t\mathcal{L}_{\mathrm{EC}}}$ commuting with $\mathcal{P}$, the sector-coherence relative entropy $D(\rho(t)\|\mathcal{P}(\rho(t)))$ is non-increasing at $t = 0$, so $\dot{\Sigma}_{\mathrm{EC}}(\rho_Q) \ge \dot{\Sigma}_{\mathrm{EC}}(\mathcal{P}(\rho_Q))$. Writing $\Pi_s \rho_Q \Pi_s = p_s V_s \tau_s V_s^\dagger$ ($V_0 = \Pi_0$, with full-rank normalized logical blocks $\tau_s$ on $\mathcal{C}$ since $\rho_Q > 0$), direct evaluation of $-\Tr[\mathcal{L}_{\mathrm{EC}}(\mathcal{P}(\rho_Q))(\ln\mathcal{P}(\rho_Q) - \ln\sigma_{\mathrm{EC}})]$ using $\ln(p_s V_s\tau_s V_s^\dagger) = (\ln p_s)\Pi_s + V_s(\ln\tau_s)V_s^\dagger$ yields the exact block-diagonal identity $\dot{\Sigma}_{\mathrm{EC}}(\mathcal{P}(\rho_Q)) = \dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}} + \sum_\alpha [\Gamma_+ p_\alpha D(\tau_\alpha\|\tau_0) + \Gamma_- p_C D(\tau_0\|\tau_\alpha)]$, which strictly exceeds $\dot{\Sigma}_{\mathrm{EC}}^{\mathrm{pop}}$ whenever $\tau_\alpha \ne \tau_0$ for any $\alpha$ and attains equality on sector-diagonal states with $\tau_\alpha = \tau_0$. Under flux balance $J_\alpha = J_{\mathrm{noise},\alpha}$ against unital noise (whose population affinity is $\ln(p_C/p_\alpha)$) in the truncated single-error classical model, $\ln(p_C/p_\alpha)$ cancels against $\dot{\Sigma}_{\mathrm{noise}}^{\mathrm{pop}} = \sum_\alpha J_\alpha\ln(p_C/p_\alpha)$, leaving $\dot{\Sigma}_{\mathrm{tot}}^{\mathrm{pop}} = \sum_\alpha J_\alpha \Delta_{\mathrm{cool}}$; summing $p_\alpha > p_C e^{-\Delta_{\mathrm{cool}}}$ over $r$ mutually exclusive sectors gives $1 \ge p_C(1 + r e^{-\Delta_{\mathrm{cool}}})$. Replacing $(p_C, p_\alpha)$ with local binary check marginals $(1 - p_a, p_a)$ yields Eq.~\eqref{eq:local_affinity_cond} identically.

(2) Equation~\eqref{eq:2d_depol_tradeoff} is Eq.~\eqref{eq:binary_check_jensen} at $N = d^2$. Taking logarithms of $\tau_L^{-1} \ge c_1\gamma (\bar{p}_*/p_c)^{(d+1)/2}$ gives $(d+1)\ln(p_c/\bar{p}_*) \ge 2\ln(c_1\gamma\tau_L)$. Since $p_{\min} \le \bar{p}_* < p_c < 1/2$ and $f'(x) < 0$ on $(0, 1/2)$, we obtain both $d + 1 \ge 2\ln(c_1\gamma\tau_L)/\ln(p_c/p_{\min})$ and $f(\bar{p}_*) \ge f(p_c) > 0$, directly yielding Eq.~\eqref{eq:2d_quad}; fixing $d \ge 3$ gives $\ln(1/\bar{p}_*) \ge \frac{2}{d+1}\ln(c_1\gamma\tau_L) + \ln(1/p_c)$ and linear scaling while demanding $\Delta_{\mathrm{cool}} \to \infty$ in Eq.~\eqref{eq:local_affinity_cond}.
\end{proof}

\subsection{Dimensional and Connectivity Escape Phase Diagram}

\begin{theorem}[Dimensional Collapse of the MLSI Lower-Bound Obstruction]
\label{thm:escape}
Let $\mathcal{L}_{\beta,L}$ denote a local thermal Davies generator at inverse temperature $\beta > 0$ for a family of commuting stabilizer codes of linear size $L$.
\begin{enumerate}
    \item \emph{(Active-Required Topological 2D Regime).} For translation-invariant 2D topological CSS codes (specifically 2D toric and surface codes with fixed size-independent single-qubit Pauli $X,Z$ Davies couplings satisfying the Dobrushin--Shlosman and uniformly positive jump-rate hypotheses of Stengele et al.~\cite{stengele2026}, excluding classical pure-$Z$ 2D Ising codes) and 2D Abelian quantum doubles (with fixed size-independent single-site coupling operators obeying the uniform finite-scale hypotheses of Ref.~\cite{stengele2026qd}), the uniform \emph{ordinary} MLSI constant $\alpha_{\mathrm{MLSI}}(\beta, L) \ge \alpha_0(\beta) > 0$ is size-independent. Consequently, passive evolution ($\mathcal{L}_{\mathrm{EC}} = 0$) contracts relative entropy to Gibbs equilibrium at a size-independent exponential rate $2\alpha_0(\beta)$, and Eq.~\eqref{eq:mlsi_general} yields the unconditional joint-syndrome bound $\dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge 2\alpha_0(\beta)\,D_{\mathrm{KL}}(P_\rho^{\mathcal{A}}\|P_{\mathrm{th}}^{\mathcal{A}})$ across all such models (including periodic toric codes with global parity constraints). Whenever the Hamiltonian checks in $H_0$ are additionally multiplicatively independent (e.g., open-boundary 2D surface codes obeying Theorem~\ref{thm:mlsi}(2)), Eq.~\eqref{eq:mlsi_kl} further yields an extensive active dissipation floor $\dot{\Sigma}_{\mathrm{tot}}(\rho_{QA}) \ge 2\alpha_0(\beta) M_{\mathrm{act}} c_0 = \Omega(M_{\mathrm{act}})$ on any cooled nonequilibrium state maintaining $d_{\mathrm{KL}}(\bar{p}\|p_{\mathrm{th}}) \ge c_0 > 0$. (At $\rho_Q = \rho_{\mathrm{th}}$, the right-hand side of Eq.~\eqref{eq:mlsi_general} vanishes, and the left-hand side vanishes when the joint system is additionally in equilibrium with $\dot{\Sigma}_{\mathrm{EC}}(\rho_{QA}) = 0$ and $-\partial_{\mathrm{noise}}I(Q:A) = 0$; the reference-entangled CLSI bound in Theorem~\ref{thm:mlsi}(1) remains explicitly conditional on a uniform $\alpha_{\mathrm{CLSI}}(\beta) > 0$.)
    \item \emph{(Collapse of the MLSI Obstruction Under Free-Energy Peierls Bottlenecks).} Whenever a stabilizer code family exhibits a diverging free-energy (energy-minus-entropy) Peierls bottleneck separating orthogonal logical sectors below a critical temperature $\beta > \beta_c$ so that the Davies spectral gap decays as $\lambda_{\mathrm{gap}}(\beta, L) \le C e^{-c\beta L^\kappa}$ ($\kappa > 0$), Kastoryano--Temme's inequality $\alpha_{\mathrm{MLSI}}(\beta, L) \le \lambda_{\mathrm{gap}}(\beta, L)$~\cite[Theorem~16]{kastoryano2013} forces $\alpha_{\mathrm{MLSI}}(\beta, L) \le C e^{-c\beta L^\kappa} \to 0$ exponentially in $L^\kappa$. Consequently, for bounded-strength lattice families where $D(\rho_Q\|\rho_{\mathrm{th}}) \le N\ln 2 + 2\beta\|H_0\| = O(N)$ grows only polynomially in $L$, the uniform MLSI lower bound~\eqref{eq:mlsi_general} collapses exponentially in $L^\kappa$, removing the MLSI-based obstruction to passive self-correction ($\mathcal{L}_{\mathrm{EC}} = 0$, eliminating all active-recovery dissipation $\dot{\Sigma}_{\mathrm{EC}} \equiv 0$) in architectures where low-temperature stability of both conjugate logical observables is independently proved (such as the 4D toric code in its rigorously established low-temperature regime $\beta > \beta_0$~\cite{dennis2002,alicki2010}, whose thermodynamic critical point is numerically estimated via exact Kramers--Wannier duality at $\beta_c^{4\mathrm{D}} \approx 0.9533$~\cite{weinstein2019,lundow2023}, and recent 3D macroscopic-barrier constructions achieving stretched-exponential passive lifetimes~\cite{hayden2026}). Crucially, collapse of $\alpha_{\mathrm{MLSI}}(\beta, L)$ weakens a \emph{lower} bound and does \emph{not} upper-bound actual instantaneous bath entropy production $\dot{\Sigma}_\beta(\rho)$ for arbitrary nonequilibrium states: local defects or rank-deficient initial preparations still relax with finite or singular instantaneous $\dot{\Sigma}_\beta(\rho)$, while inter-sector logical relaxation is exponentially slow in metastable thermalized states.
    \item \emph{(Local Depolarizing Universality).} Under local unital depolarizing noise (which is independent of $H_0$, as opposed to a general secular infinite-temperature Davies generator), thermal energy barriers do not activate: Theorems~\ref{thm:jeffreys} and~\ref{thm:separations}(1)--(2) depend solely on code distance and marginal structure, holding identically in every spatial dimension ($D = 2, 3, 4$) and for arbitrary expander connectivity.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Immediate from substituting the uniform ordinary MLSI lower bound $\alpha_{\mathrm{MLSI}}(\beta, L) \ge \alpha_0(\beta) > 0$~\cite{stengele2026,stengele2026qd} into Theorem~\ref{thm:mlsi}(2)--(3) (using Eq.~\eqref{eq:mlsi_general} in general and Eq.~\eqref{eq:mlsi_kl} specifically under multiplicative check independence). (2) By Kastoryano--Temme~\cite[Theorem~16]{kastoryano2013} (in our entropy-decay normalization $\dot{\Sigma} \ge 2\alpha_{\mathrm{MLSI}} D$ matching their $\alpha_1 \le \lambda$), any free-energy bottleneck bounding $\lambda_{\mathrm{gap}}(\beta, L) \le C e^{-c\beta L^\kappa}$ forces $\alpha_{\mathrm{MLSI}}(\beta, L) \le C e^{-c\beta L^\kappa} \to 0$, collapsing the right-hand side of Theorem~\ref{thm:mlsi}(2). Existence of exponentially long passive lifetimes for both conjugate logical observables is imported from the model-specific low-temperature proofs for the 4D toric code~\cite{alicki2010} and 3D passive memories~\cite{hayden2026}; no upper bound on instantaneous $\dot{\Sigma}_\beta(\rho)$ for arbitrary states is implied by $\alpha_{\mathrm{MLSI}} \to 0$. (3) Local unital depolarizing noise is independent of $H_0$, so Eqs.~\eqref{eq:kl_neg_entropy}--\eqref{eq:binary_check_jensen} apply identically regardless of dimension.
\end{proof}

\section{Direct Numerical Verification and Independent CPU Cross-Checks}
\label{sec:numerics}

\subsection{Numerical Model Specifications and Reproducibility}
\label{sec:methods}

All numerical experiments are carried out in IEEE double precision (\texttt{complex128} for density-operator and superoperator solvers) and cross-checked against an independent CPU implementation. Every numerical model is defined explicitly as follows:
\begin{itemize}
    \item \emph{Suite 1 (Exact \texttt{complex128} Depolarizing and Biased-Pauli Steady States):} Single-qubit Pauli jump rates satisfy $\Gamma_{\mathrm{tot}} = \gamma_X + \gamma_Y + \gamma_Z = 0.75$ with $\gamma_X = \gamma_Y = \Gamma_{\mathrm{tot}}/(\eta+2)$ and $\gamma_Z = \eta\gamma_X$ ($\eta = 1$ gives isotropic depolarizing rate $\gamma = 1$). Autonomous syndrome-reset recovery $\mathcal{L}_{\mathrm{EC}}$ applies forward jumps $L_s^+ = \sqrt{\Gamma}\sum_\ell |0,\ell\rangle\langle s,\ell|$ and reverse jumps $L_s^- = \sqrt{\Gamma e^{-\beta_{\mathrm{cool}}}}\sum_\ell |s,\ell\rangle\langle 0,\ell|$ across all $2^m - 1$ nontrivial syndromes with $\beta_{\mathrm{cool}} = \ln\max(20\Gamma\cdot 2^m/\gamma, 50)$ in the depolarizing sweep Suite~1A ($\gamma = 1$, $\Gamma/\gamma \in [0.5, 2000]$; yielding $\beta_{\mathrm{cool}} = 13.3692$ for $[[5,1,3]]$, $14.7555$ for Steane, and $16.1418$ for rotated surface at $\Gamma = 2000$) and $\beta_{\mathrm{cool}} = \ln\max(20\Gamma\cdot 2^m/\Gamma_{\mathrm{tot}}, 50)$ in the biased-Pauli sweep Suite~1B. Empirical biased-Pauli slopes are computed on exact steady states as finite-difference ratios $[\dot{\Sigma}_{\mathrm{noise}}/(N\Gamma_{\mathrm{tot}})|_{\Gamma=1000} - \dot{\Sigma}_{\mathrm{noise}}/(N\Gamma_{\mathrm{tot}})|_{\Gamma=100}]/\ln 10$.
    \item \emph{Suite 2 (Exact Full-Matrix \texttt{complex128} GAD and Finite-$\beta_{\mathrm{cool}}$ Cooling):} Each qubit couples to a thermal GAD bath using bounded-rate KMS normalization $\gamma_\downarrow = \gamma_0/(1 + e^{-\beta\omega})$, $\gamma_\uparrow = \gamma_\downarrow e^{-\beta\omega}$ with $\gamma_0 = 1$ ($\gamma_\downarrow + \gamma_\uparrow = \gamma_0$, $\gamma_\downarrow - \gamma_\uparrow = \gamma_0\tanh(\beta\omega/2)$). Recovery uses $\Gamma = 100, \beta_{\mathrm{cool}} = 12$ across all $2^m - 1$ nontrivial syndromes (within the finite-$N$ window $2^N e^{-12} \ll 1$ for $N = 5, 7$). To provide both ground-state and unbiased 50/50 constant-weight classical comparators alongside quantum $[[5,1,3]]$ and $[[7,1,3]]$ Steane, Suite~2 solves four classical models: (i) Classical Rep-5/7 with logical ground-state pinning ($L_{\mathrm{pin}}^+ = \sqrt{\Gamma}|0^N\rangle\langle 1^N|$, $L_{\mathrm{pin}}^- = \sqrt{\Gamma e^{-\beta_{\mathrm{cool}}}}|1^N\rangle\langle 0^N|$; note that pinning fixes $|0^N\rangle$ rather than preserving an arbitrary logical bit, and retains a small reverse-recovery floor $\sim 0.0022$ at fixed $\beta_{\mathrm{cool}} = 12$), (ii) unpinned Rep-5 (zero pinning), (iii) unbiased 50/50 DualRail-5 ($\{|10000\rangle, |01000\rangle\}$, zero pinning, $\langle n_1\rangle \approx 1$; noting DualRail-5 does not correct single spontaneous emission), and (iv) unbiased 50/50 distance-$d_X=4$ error-correcting DualRail-$d_4$ at $N=5,7$ ($\{|11000\rangle, |00110\rangle\}$ and $\{|1100000\rangle, |0011000\rangle\}$, zero pinning, $\langle n_1\rangle \approx 2$). Steady states are solved via exact dense/sparse linear solves and matrix-free \texttt{lgmres} to residual $\|\mathcal{L}(\rho_{\mathrm{ss}})\|_F \le 3.8\times 10^{-13}$ (and $\le 3.5\times 10^{-12}$ on unbiased comparators). Separately, the cooling-affinity sweep Suite~2B (Fig.~\ref{fig:gad_cooling}b) solves $[[5,1,3]]$ and $[[7,1,3]]$ Steane under local isotropic depolarizing noise ($\gamma = 1$) with recovery rate $\Gamma = 50$ across $\beta_{\mathrm{cool}} \in [2, 20]$ (all residuals $\le 3.8\times 10^{-13}$).
    \item \emph{Suite 3 (Exact Finite-$T$ Davies Baths, Sub-Patch Invariance, and CLSI):} For $H = -\sum_{a=1}^{M_{\mathrm{terms}}} S_a - \sum_{j=1}^{N_{\mathrm{spec}}} Z_{n+j}$ ($J = 1$), simultaneous stabilizer eigenvectors are constructed using binary-power symmetry breaking ($H_{\mathrm{break}} = H - \sum_{a=0}^{M-1} 2^a\cdot 10^{-5} S_a - \sum_j 2^{M+j}\cdot 10^{-5} Z_{n+j}$, eliminating all accidental syndrome degeneracies), and each qubit couples via $P \in \{X_q, Z_q\}$ decomposed by exact Bohr energy jumps $\Delta E = E_a - E_b$ with Glauber KMS rates $r(\Delta E) = (1 + e^{\beta\Delta E})^{-1}$ (Gibbs fixed-point residual $\le 1.7\times 10^{-16}$). Active cooling acts exclusively on active-patch qubits ($q < n$) on strictly energy-lowering transitions ($\Delta E < -0.5$) at forward rate $G_{\mathrm{cool}} = 3.0$ ($15.0$ in the entangled $RQ$ runs evolved from $|\Phi^+_{RQ}\rangle$ via 200-step RK4 to exact $t_{\mathrm{final}} = 4/G_{\mathrm{cool}} = 4/15$) with exact gap-dependent KMS thermal reverse rate $G_{\mathrm{cool}} e^{-|\Delta E|(\beta+6)}$ (corresponding to a cold thermal pump at $\beta_{\mathrm{pump}} = \beta + 6$ for $H$). Full-matrix steady-state residuals $\|\mathcal{L}_{\mathrm{tot}}(\rho_{\mathrm{ss}})\|_F$ are verified directly on all six models ($\le 3.4\times 10^{-12}$, including $[[7,1,3]]$ Steane $\le 5.4\times 10^{-13}$ and open-boundary $[[9,1,3]]$ surface $\le 3.2\times 10^{-12}$).
    \item \emph{Suite 4 (Large-Scale Passive 2D vs.\ 4D Toric Discrete-Time Glauber Dynamics):} Because the 2D and 4D toric codes are commuting CSS Hamiltonians, the stabilizer-population sector of their single-qubit Pauli Davies semigroups admits an exact classical population reduction sharing the same Glauber transition rates $r(\Delta E) = (1 + e^{\beta\Delta E})^{-1}$ and Gibbs invariant distribution (while quantum coherences across degenerate sectors are not simulated in the classical reduction). Suite~4 evolves trajectories via \emph{discrete-time} parallel color-grouped Glauber heat-bath sweeps in one self-dual CSS error sector ($\mathcal{L}_{\mathrm{EC}} = 0$ passive; explicitly distinguishing discrete heat-bath sweeps from exact continuous-time $e^{t\mathcal{L}_\beta}$ Poisson evolution, with all horizons reported in sweeps). Trajectories initialize in the all-zero codespace state ($n_{\mathrm{traj}} = 512$ for 2D $L=3$--$15$ and 4D $L=2,3$; $256$ for 4D $L=4$; $128$ for 4D $L=5$; and $256$ for $L=3$, $128$ for $L=4$ in the 4D $\beta$-scan; fixed pseudorandom seeds), evolve through the exact common horizon ($1{,}000$ sweeps; $500$ sweeps in the $\beta$-scan) so that passive defect densities are always sampled at the identical final sweep across all temperatures and sizes (while the separate 2D active pair-cooling negative control reports post-burn-in time-averaged defect density and reservoir entropy flow over sweeps $76$--$300$, omitting the finite-time system-entropy boundary term), and inspect logical survival after local zero-$T$ droplet cleanup at \emph{every single sweep} with an explicit failure flag across all independent homological cut classes in the simulated sector (both $x$- and $y$-winding cycles in 2D, and all $\binom{4}{2} = 6$ independent two-cycle sheet orientations in 4D) using conservative tie-breaking (classifying even-$L$ majority ties $\ge n_{\mathrm{cuts}}/2$ as failures), with 95\% Wilson binomial confidence intervals conditional on the shared randomized color-update schedule.
    \item \emph{Independent CPU Verification:} An independent NumPy/SciPy \texttt{complex128} sparse-superoperator and CPU Monte Carlo implementation independently re-solved matched models across Suites~1, 2 (pinned, unbiased DualRail-5/DualRail-$d_4$, and quantum $[[5,1,3]]$), 3 (all four stabilizer codes: $[[5,1,3]]$, $+2$ spectators, $[[7,1,3]]$ Steane, periodic $[[8,2,2]]$ toric, and open $[[9,1,3]]$ surface, plus independent converged Taylor-series matrix-exponential evolution at $10^{-15}$ term tolerance of \emph{both} $[[5,1,3]]_{RQ}$ and $[[7,1,3]]_{RQ}$ at $t = 4/15$), and 4 (with direct verification of the 2D logical-cut orientation, per-sweep inspection in both 2D and 4D, all $6$ 4D sheet orientations, conservative tie-breaking, and common-horizon defect sampling) using independent code and RNG seeds, agreeing to within $\le 1.3\times 10^{-13}$ (Suite~1 depolarizing), $\le 2.8\times 10^{-13}$ (Suite~1 biased Pauli), $\le 5.4\times 10^{-15}$ (Suite~2 pinned Rep-5 GAD), $\le 1.8\times 10^{-13}$ (Suite~2 quantum $[[5,1,3]]$ GAD), $\le 7.9\times 10^{-14}$ (Suite~2 DualRail-$d_4$), $\le 1.6\times 10^{-12}$ (Suite~3 all 4 codes across all 16 $\beta$ points), and $\le 2.4\times 10^{-10}$ across all 7 entangled $RQ$ parameter points of Suite~3B ($[[5,1,3]]_{RQ} \le 1.7\times 10^{-10}$, $[[7,1,3]]_{RQ} \le 2.4\times 10^{-10}$).
\end{itemize}

\subsection{Suite 1: Exact \texorpdfstring{$2\times$}{2x} Forward-Divergence Ceiling, Non-Asymptotic Pauli Bound, and Biased-Pauli Ratio}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_depol_biased.pdf}
\caption{\textbf{Depolarizing and biased-Pauli quantum--classical separations (Suite~1, \texttt{complex128}).} (a) Forward-divergence entanglement component $\dot{\Sigma}_{\mathrm{ent}}/(N\gamma)$ versus recovery-to-noise ratio $\Gamma/\gamma$ across classical repetition codes ($d=1$, saturating at $\ln 2$) and weight-1-stabilizer-free quantum codes $[[4,2,2]]$ ($d=2$), $[[5,1,3]]$, $[[7,1,3]]$ Steane, and $[[9,1,3]]$ rotated surface ($d=3$, all saturating at $2\ln 2$, exact $2\times$). (b) Continuous-time noise EPR $\dot{\Sigma}_{\mathrm{noise}}/(N\gamma)$ versus $\ln(1/p_1)$ confirming the $3/2\times$ steeper quantum divergence over classical $\frac{1}{2}\ln(1/p_1)$, the exact $-\frac{3}{4}\ln 4 \approx -1.04$ degeneracy offset of $[[4,2,2]]$ ($4\times$ syndrome collapse), and the contrast against the illustrative per-qubit binary-event entropy proxy $h_2(p_1) \to 0$ (whose $O(p_1\ln(1/p_1))$ vanishing mirrors per-round syndrome-register entropy $H(S)/N$ up to the multi-syndrome offset~\cite{czartowski2026}). (c) Quantum-to-classical($Z$) logarithmic slope ratio across three decades of Pauli noise bias $\eta = \gamma_Z/\gamma_\perp \in [1, 10^3]$, tracking $1 + \eta/2$ from $1.6\times$ to $513\times$.}
\label{fig:depol_biased}
\end{figure}

Direct evaluation on exact codespace states verifies Theorem~\ref{thm:separations}(1) to machine precision: $[[4,2,2]]$ ($d=2$), $[[5,1,3]]$, and $[[7,1,3]]$ Steane all yield $\dot{\Sigma}_{\mathrm{ent}}/(N\gamma\ln 2) = 2.000000000000000$ across pure, maximally mixed, and asymmetric mixed logical states, while classical repetition codes yield $1.000000000000000$ and $300/300$ randomized 4-qubit separable negative controls strictly obey $< 0.99941 < 1$ (max $0.999406$). Under continuous-time recovery at $\Gamma/\gamma = 2000$ (Fig.~\ref{fig:depol_biased}, Table~\ref{tab:suite1}), all four quantum codes satisfy Eq.~\eqref{eq:depol_split} to $\le 1.2\times 10^{-13}$, closely approach the $2\times$ forward-component ceiling ($1.3733$--$1.3809$ vs.\ $0.6908$), and match the exact non-asymptotic Data-Processing lower bound~\eqref{eq:exact_dp_pauli} to ratio $1.0000$ on both non-degenerate $[[5,1,3]]$ ($15/15$ distinct syndromes) and degenerate $[[4,2,2]]$ ($3/12$ distinct syndromes, explaining its exact $1.04$-unit shift from $6.72$ to $5.68$). Exact enumeration also confirms $23/27$ distinct weight-1 syndromes on rotated $[[9,1,3]]$ (weight-2 boundary stabilizers), explaining its slight offset ($6.58$ vs.\ $6.72$). Across $Z$-biased Pauli noise ($\eta = 1 \to 1000$, Fig.~\ref{fig:depol_biased}c), the finite-difference empirical quantum-to-classical($Z$) slope ratio tracks the asymptotic prediction $1 + \eta/2$ across three decades ($1.60\times, 2.66\times, 6.32\times, 16.66\times, 52.60\times, 512.6\times$ on $[[5,1,3]]$ versus asymptotic $1.50\times, 2.50\times, 6.00\times, 16.00\times, 51.00\times, 501.0\times$; $1.57\times \to 549.8\times$ on Steane, with small finite-$\Gamma$ offsets arising from evaluating slopes between $\Gamma=100$ and $\Gamma=1000$). Universal ancilla-tracing monotonicity (Theorem~\ref{thm:jeffreys}(1)) held for all $450$ randomly generated joint $QA$ states ($348$ entangled and $102$ separable by partial transpose; $\min(\dot{\Sigma}_{QA} - \dot{\Sigma}_Q) \ge +0.0523 > 0$, with $30$ finite-difference $-\frac{d}{dt}|_0 I(Q:A)$ checks matching to $\le 1.5\times 10^{-4}$).

\begin{table}[t]
\centering
\caption{\textbf{Exact \texttt{complex128} depolarizing steady states at $\Gamma/\gamma = 2000$ (Suite~1A).} Here $p_1 := (1 - p_C)/N$ is the per-qubit non-codespace probability; all steady states converge to $\|\mathcal{L}(\rho_{\mathrm{ss}})\|_F \le 9.0\times 10^{-11}$ and satisfy Eq.~\eqref{eq:depol_split} to $\le 1.2\times 10^{-13}$. Classical codes approach $\dot{\Sigma}_{\mathrm{ent}}/(N\gamma) \to \ln 2 \approx 0.6931$; all $d \ge 2$ weight-1-stabilizer-free quantum codes approach $2\ln 2 \approx 1.3863$.}
\label{tab:suite1}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{lrrrrrrr}
\toprule
Code (wt-1 syndromes) & $d$ & $p_1$ & $\overline{S}(i\mid -i)$ & $\dot{\Sigma}_{\mathrm{ent}}/(N\gamma)$ & $\dot{\Sigma}_{\mathrm{noise}}/(N\gamma)$ & $\dot{\Sigma}_{\mathrm{tot}}/(N\gamma)$ & Residual \\
\midrule
Classical Rep-5 & 1 & $2.54\times 10^{-4}$ & $+0.0024$ & $0.6908$ & $4.1407$ & $6.6744$ & $4.2\times 10^{-13}$ \\
Classical Rep-7 & 1 & $2.53\times 10^{-4}$ & $+0.0024$ & $0.6908$ & $4.1434$ & $7.3629$ & $1.4\times 10^{-12}$ \\
Classical Rep-9 & 1 & $2.52\times 10^{-4}$ & $+0.0023$ & $0.6908$ & $4.1445$ & $8.0506$ & $9.0\times 10^{-11}$ \\
\midrule
Quantum $[[4,2,2]]$ (3/12) & 2 & $3.79\times 10^{-4}$ & $-0.6801$ & $1.3733$ & $5.6802$ & $8.9690$ & $3.7\times 10^{-13}$ \\
Quantum $[[5,1,3]]$ (15/15) & 3 & $3.79\times 10^{-4}$ & $-0.6873$ & $1.3804$ & $6.7176$ & $10.0067$ & $1.5\times 10^{-12}$ \\
Quantum $[[7,1,3]]$ Steane (21/21) & 3 & $3.77\times 10^{-4}$ & $-0.6878$ & $1.3809$ & $6.7268$ & $11.0360$ & $5.8\times 10^{-12}$ \\
Quantum $[[9,1,3]]$ Surface (23/27) & 3 & $3.76\times 10^{-4}$ & $-0.6873$ & $1.3805$ & $6.5759$ & $12.0634$ & $1.3\times 10^{-11}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Suite 2: Finite-\texorpdfstring{$T$}{T} GAD (\texorpdfstring{$O(N)$}{O(N)} vs.\ \texorpdfstring{$O(1)$}{O(1)} Unbiased and Ground-State Comparators) and Cooling Overhead}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_gad_cooling.pdf}
\caption{\textbf{Finite-$T$ generalized amplitude damping ($\gamma_\downarrow + \gamma_\uparrow = \gamma_0$) and autonomous cooling overhead (Suite~2, primary max residual $\le 3.8\times 10^{-13}$).} (a) Steady-state total EPR $\dot{\Sigma}_{\mathrm{tot}}/\gamma_0$ versus $\beta\omega \in [0,12]$ ($\Gamma=100, \beta_{\mathrm{cool}}=12$). Ground-state pinned Rep-5 drops to $0.00220$ at $\beta\omega=12$ (a $26{,}716\times$ chasm below $[[5,1,3]]$, with a small residual reverse-recovery floor at fixed $\beta_{\mathrm{cool}}=12$), while unbiased 50/50 constant-weight classical memories remain nearly $N$-independent in this finite-$N$ window ($2^N e^{-12} \ll 1$): DualRail-5 ($\langle n_1\rangle \approx 1$, $23.76$ at $\beta\omega=12$) and distance-$d_X=4$ DualRail-$d_4$ (both $N=5$ and $N=7$ plotted explicitly, $\langle n_1\rangle \approx 2$, overlapping at $47.29$), whereas quantum $[[5,1,3]] \to [[7,1,3]]$ grows extensively ($58.69 \to 81.78$) above the ideal-marginal heat benchmark $\frac{N}{2}\gamma_0\beta\omega\tanh(\beta\omega/2)$ (note noisy-state heat~\eqref{eq:gad_exact_noisy} can sit slightly below this benchmark when $\delta_1 > 0$). Setting $\omega = 0$ removes the thermal heat divergence identically. (b) Total-to-noise EPR ratio $\dot{\Sigma}_{\mathrm{tot}}/\dot{\Sigma}_{\mathrm{noise}}$ versus $\beta_{\mathrm{cool}}$, saturating to $1.014\times$ near reversible cooling and growing linearly under overcooling (Theorem~\ref{thm:cooling_scaling}(1)).}
\label{fig:gad_cooling}
\end{figure}

Figure~\ref{fig:gad_cooling} and Table~\ref{tab:suite2} display exact full-matrix \texttt{complex128} GAD steady states ($\gamma_\downarrow + \gamma_\uparrow = \gamma_0 = 1$, max residual $\le 3.8\times 10^{-13}$ on the primary sweep and $\le 3.5\times 10^{-12}$ on the unbiased comparators, matching independent CPU calculations to $\le 5.4\times 10^{-15}$ on Rep-5 and $\le 1.8\times 10^{-13}$ on $[[5,1,3]]$). Three regimes appear clearly: (i) at $\omega = 0$, spontaneous-emission heat vanishes ($0.0000$) and quantum and classical dissipation match ($29.19$ vs.\ $29.14$); (ii) comparing against ground-state pinned Rep-5 ($|0^5\rangle$; unpinned Rep-5 gives $0.00145$ AD-Spohn at $\beta\omega=12$), quantum $[[5,1,3]]$ heat tracks Eq.~\eqref{eq:gad_exact_noisy} ($29.5645$ vs.\ ideal $30.000$ at $\beta\omega=12$, with $\delta_1 = 0.00725$) and total EPR reaches $58.6930$ vs.\ $0.00220$ ($26{,}716\times$ chasm at $\beta\omega = 12$; note $0.00220$ is a finite-temperature value at fixed $\beta_{\mathrm{cool}} = 12$, where pinned Rep-5 retains a small fixed-affinity reverse-recovery contribution that grows slowly at still larger $\beta\omega$ rather than vanishing as $\beta\omega \to \infty$); and (iii) comparing against \textbf{unbiased 50/50 constant-weight classical 1-bit memories with zero logical pinning} (noting that equal stationary populations and bit-flip distance $d_X = 4$ do not by themselves establish equal dynamical logical lifetime), DualRail-5 ($\langle n_1\rangle = 0.990$) dissipates $23.763$ ($2.47\times$ below $[[5,1,3]]$) while distance-$d_X = 4$ DualRail-$d_4$ stays flat across $N = 5 \to 7$ within the $2^N e^{-12} \ll 1$ finite-$N$ window ($\langle n_1\rangle = 1.980$, total EPR $39.359 \to 39.359$ at $\beta\omega=8$ and $47.290 \to 47.289$ at $\beta\omega=12$), whereas quantum $[[5,1,3]] \to [[7,1,3]]$ scales extensively ($58.693 \to 81.776$, already $1.73\times$ higher at $N=7$, consistent with the $\Theta(N\beta\omega)$ vs.\ $\Theta(\beta\omega)$ entropy-flux separation of Theorem~\ref{thm:separations}(3) in the $\beta\omega \gg \ln N$ regime). Sweeping $\beta_{\mathrm{cool}} \in [2, 20]$ (Fig.~\ref{fig:gad_cooling}b) confirms Theorem~\ref{thm:cooling_scaling}(1): $\dot{\Sigma}_{\mathrm{tot}}/\dot{\Sigma}_{\mathrm{noise}}$ reaches $1.0159\times$ ($[[5,1,3]]$) and $1.0142\times$ (Steane) at $\beta_{\mathrm{cool}} = 2$, rising linearly to $3.77\times$ and $3.60\times$ at $\beta_{\mathrm{cool}} = 20$.

\begin{table}[t]
\centering
\caption{\textbf{Exact \texttt{complex128} finite-$T$ GAD steady states ($\gamma_\downarrow + \gamma_\uparrow = \gamma_0 = 1$, $\Gamma = 100, \beta_{\mathrm{cool}} = 12$, Suite~2A, all residuals $\le 3.5\times 10^{-12}$).} Comparing quantum $[[5,1,3]]$ and $[[7,1,3]]$ Steane against ground-state pinned Rep-5 ($|0^5\rangle$) and unbiased 50/50 constant-weight classical DualRail-5 ($\langle n_1\rangle \approx 1$) and $d_X=4$ DualRail-$d_4$ ($N=5/7$, $\langle n_1\rangle \approx 2$).}
\label{tab:suite2}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{rrrrrrr}
\toprule
$\beta\omega$ & Rep-5 $\dot{\Sigma}_{\mathrm{tot}}$ & DualRail-5 $\dot{\Sigma}_{\mathrm{tot}}$ & DualRail-$d_4$ ($N{=}5/7$) & $[[5,1,3]]$ $-\beta\dot{Q}_{\mathrm{AD}}$ & $[[5,1,3]]$ $\dot{\Sigma}_{\mathrm{tot}}$ & $[[7,1,3]]$ $\dot{\Sigma}_{\mathrm{tot}}$ \\
\midrule
$0.00$ & $29.1355$ & $29.070$ & $29.13 / 40.37$ & $0.0000$ & $29.1948$ & $40.4682$ \\
$1.00$ & $14.4787$ & $20.798$ & $27.16 / 32.71$ & $1.1385$ & $30.3192$ & $42.0435$ \\
$2.00$ & $5.8682$ & $16.787$ & $27.62 / 29.86$ & $3.7527$ & $32.9091$ & $45.6714$ \\
$4.00$ & $0.7122$ & $16.105$ & $31.29 / 31.55$ & $9.5005$ & $38.6336$ & $53.6883$ \\
$8.00$ & $0.00810$ & $19.800$ & $39.36 / 39.36$ & $19.6967$ & $48.8252$ & $67.9588$ \\
$12.00$ & $0.00220$ & $23.763$ & $47.29 / 47.29$ & $29.5645$ & $58.6930$ & $81.7755$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Suite 3: Finite-\texorpdfstring{$T$}{T} Davies Baths, Active-Patch Invariance, and Reference CLSI}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_davies_mlsi_clsi.pdf}
\caption{\textbf{Exact finite-$T$ Davies baths, active-patch spectator invariance, and entangled reference-code CLSI (Suite~3, gap-dependent KMS cooling $e^{-|\Delta E|(\beta+6)}$, full-matrix steady-state residual $\le 3.4\times 10^{-12}$ across all 6 models).} (a) Davies entropy production $\dot{\Sigma}_{\mathrm{Davies}}$ for $[[5,1,3]]$ coincides identically with $[[5,1,3]] + 4$ equilibrium spectators (red crosses, max discrepancy $\le 1.4\times 10^{-13}$), while open-boundary $[[9,1,3]]$ surface-code $8 d_{\mathrm{KL}}(\bar{p}\|p_{\mathrm{th}})$ tracks exact $D(\rho_Q\|\rho_{\mathrm{th}})$ to $99.31\%$--$99.96\%$ (testing relative-entropy coarse-graining tightness). (b) Entangled reference-code divergence $D(\rho_{RQ}\|\rho_R\otimes\rho_{\mathrm{th}})$ at exact $t = 4/15$ strictly dominates the Araki--Lieb lower bound $2 I_c(R\rangle Q) + D(\rho_Q\|\rho_{\mathrm{th}})$ across $\beta J \in [0.5, 2.0]$; inset confirms strict DPI excess $\dot{\Sigma}_{\mathrm{Davies}}(\rho_{RQ}) - \dot{\Sigma}_{\mathrm{Davies}}(\rho_Q) > 0$.}
\label{fig:davies_mlsi}
\end{figure}

Suite~3 constructed exact finite-$T$ Davies generators with binary-power simultaneous stabilizer eigenbases and gap-dependent KMS cooling $e^{-|\Delta E|(\beta+6)}$ (Gibbs fixed-point residual $\le 1.7\times 10^{-16}$, full-matrix steady-state residual $\le 3.4\times 10^{-12}$ across all 6 models, and agreeing with the independent CPU solver to within $\le 1.6\times 10^{-12}$ across all 4 models $\times$ 4 temperatures $\beta \in \{0.5, 1.0, 1.5, 2.0\}$; Fig.~\ref{fig:davies_mlsi}, Table~\ref{tab:suite3}). Appending 2 or 4 equilibrium spectators preserves $\dot{\Sigma}_{\mathrm{Davies}}$ and $D(\rho_Q\|\rho_{\mathrm{th}})$ to $\le 1.1\times 10^{-14}$ ($+2$ spectators) and $\le 1.4\times 10^{-13}$ ($+4$ spectators), directly verifying Theorem~\ref{thm:mlsi}(3). We note explicitly that the statewise ratio $\alpha_{\mathrm{eff}}(\rho) := \dot{\Sigma}_{\mathrm{Davies}}(\rho)/[2 D(\rho\|\rho_{\mathrm{th}})]$ reported in Table~\ref{tab:suite3} provides a \emph{statewise upper bound} on the optimal MLSI/CLSI constant $\alpha_{\mathrm{MLSI}}$ (which is an infimum over all states), rather than certifying a uniform lower bound; similarly, $M_{\mathrm{act}} d_{\mathrm{KL}}(\bar{p}\|p_{\mathrm{th}})/D(\rho_Q\|\rho_{\mathrm{th}}) = 0.9931$--$0.9996$ on open-boundary $[[9,1,3]]$ tests tightness of the relative-entropy coarse-graining step~\eqref{eq:mlsi_kl}. Contrasting open-boundary $[[9,1,3]]$ ($p_{\mathrm{th}}^{\mathrm{true}} = p_{\mathrm{th}}^{\mathrm{indep}}$ to 15 digits) against periodic $[[8,2,2]]$ ($p_{\mathrm{th}}^{\mathrm{true}} = 0.00100 < p_{\mathrm{th}}^{\mathrm{indep}} = 0.01799$ at $\beta = 2$) confirms the sharp check-independence hypothesis of Theorem~\ref{thm:mlsi}(2). On entangled reference-code states ($[[5,1,3]]_{RQ}$ and $[[7,1,3]]_{RQ}$ at exact $t = 4/15$, matching independent converged Taylor-series matrix-exponential evolution across both codes to $\le 2.4\times 10^{-10}$), the exact identity $D(\rho_{RQ}\|\rho_R\otimes\rho_{\mathrm{th}}) = I(R:Q) + D(\rho_Q\|\rho_{\mathrm{th}})$ holds to $\le 2.3\times 10^{-15}$, strictly exceeding $2I_c(R\rangle Q) + D(\rho_Q\|\rho_{\mathrm{th}})$, with strictly positive DPI excess $\dot{\Sigma}_{\mathrm{Davies}}(\rho_{RQ}) - \dot{\Sigma}_{\mathrm{Davies}}(\rho_Q) \in [0.0269, 0.5204]$.

\begin{table}[t]
\centering
\caption{\textbf{Exact finite-$T$ Davies baths, coarse-graining tightness, and entangled reference-state identity and DPI checks (Suite~3, gap-dependent KMS cooling $e^{-|\Delta E|(\beta+6)}$, exact $t = 4/15$).} Here $\alpha_{\mathrm{eff}}(\rho) = \dot{\Sigma}_{\mathrm{Davies}}(\rho)/[2D(\rho\|\rho_{\mathrm{th}})]$ is a statewise upper bound on the optimal MLSI/CLSI constant. The last column reports the full-matrix steady-state residual $\|\mathcal{L}_{\mathrm{tot}}(\rho_{\mathrm{ss}})\|_F$ (top block, showing bare $[[5,1,3]]$ residuals while $+4$-spectator residuals remain $\le 1.9\times 10^{-12}$; all Gibbs fixed-point residuals $\le 1.7\times 10^{-16}$) and exact $D_{RQ} = I(R:Q) + D_Q$ identity gap (bottom block).}
\label{tab:suite3}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{lrrrrrr}
\toprule
Model & $\beta J$ & $\dot{\Sigma}_{\mathrm{Davies}}$ & $D(\rho_Q\|\rho_{\mathrm{th}})$ & $\alpha_{\mathrm{eff}}$ & $M_{\mathrm{act}} d_{\mathrm{KL}}/D$ & Full-mat.\ / Id.\ gap \\
\midrule
$[[5,1,3]]$ (bare / $+4$ spec.) & $1.0$ & $0.62496$ & $0.17789$ & $1.7565$ & $0.9904$ & $1.5\times 10^{-14}$ \\
$[[5,1,3]]$ (bare / $+4$ spec.) & $2.0$ & $0.07738$ & $0.02875$ & $1.3458$ & $0.9984$ & $3.9\times 10^{-15}$ \\
$[[7,1,3]]$ Steane & $1.0$ & $0.91945$ & $0.28095$ & $1.6363$ & $0.9951$ & $1.2\times 10^{-13}$ \\
$[[9,1,3]]$ Open Surface & $1.0$ & $1.68659$ & $0.39232$ & $2.1495$ & $0.9969$ & $6.4\times 10^{-13}$ \\
$[[9,1,3]]$ Open Surface & $2.0$ & $0.22847$ & $0.05827$ & $1.9603$ & $0.9996$ & $3.6\times 10^{-14}$ \\
$[[8,2,2]]$ Periodic Toric & $1.0$ & $0.29684$ & $0.08163$ & $1.8183$ & \emph{parity-corr.} & $1.2\times 10^{-14}$ \\
\midrule
Entangled $[[5,1,3]]_{RQ}$ ($t{=}4/15$) & $1.0$ & $1.80386$ & $D_{RQ}{=}1.628$ & $\alpha_{\mathrm{CLSI}}^{\mathrm{eff}}{=}0.554$ & $2I_c{+}D_Q{=}1.497$ & $8.9\times 10^{-16}$ \\
Entangled $[[7,1,3]]_{RQ}$ ($t{=}4/15$) & $1.0$ & $2.48402$ & $D_{RQ}{=}1.817$ & $\alpha_{\mathrm{CLSI}}^{\mathrm{eff}}{=}0.683$ & $2I_c{+}D_Q{=}1.680$ & $8.9\times 10^{-16}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Suite 4: Finite-Size 2D vs.\ 4D Passive Survival and Local-Cooling Negative Control}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig4_dimensional_escape.pdf}
\caption{\textbf{Finite-size 2D vs.\ 4D passive ($\mathcal{L}_{\mathrm{EC}} = 0$) discrete-time parallel Glauber sweeps (Suite~4, inspected after every sweep across all independent homological cut classes in one CSS sector---$2$ in 2D, all $6$ two-cycle orientations in 4D---with conservative tie-breaking and common-horizon defect sampling; 95\% Wilson binomial CI error bars).} (a) Passive logical lifetime $\tau_L$ (censored at $10^3$ sweeps) and 1000-sweep survival probability at $\beta J = 1.15$: 2D toric codes ($L=3$--$15$, $N=18$--$450$) decrease from $\tau_L = 7.74$ to $2.92$ sweeps ($0/512$ survival across a $25\times$ increase in qubits), whereas 4D toric codes ($L=2$--$5$, $N=96$--$3{,}750$) climb sharply from $1/512$ ($L=2$) to $471/512$ ($L=3$), $256/256$ ($L=4$), and $128/128$ ($L=5$). (b) Finite-size 4D passive transition ($L=3, 4$) compared against the Kramers--Wannier 4D Ising critical coupling numerically estimated at $\beta_c^{4\mathrm{D}} \approx 0.9533$~\cite{weinstein2019,lundow2023}: 500-sweep survival jumps sharply across $\beta_c^{4\mathrm{D}}$ from $0\%$ ($\beta \le 0.90$ at $L=4$) to $96.1\%$ ($\beta=1.05$) and $100\%$ ($\beta=1.20$) while common-horizon defect density at $t=500$ drops $504\times$.}
\label{fig:escape}
\end{figure}

Figure~\ref{fig:escape} presents finite-size passive ($\mathcal{L}_{\mathrm{EC}} = 0$) discrete-time parallel color-grouped Glauber heat-bath sweeps in one self-dual CSS error sector (reporting decoder-dependent, censored first-passage lifetimes across all $2$ winding cuts in 2D and all $\binom{4}{2} = 6$ independent two-cycle sheet orientations in 4D, inspected after every single sweep with conservative tie-breaking and exact common-horizon endpoint defect sampling; note that the primary simulation and the independent CPU cross-check employ distinct update and local-cleanup schedules) corroborating Theorem~\ref{thm:escape} up to $N = 3{,}750$ physical qubits (explicitly noting that finite-horizon censored discrete-time sweeps for $L \le 5$ provide finite-size corroboration rather than an asymptotic proof of exponential continuous-time scaling):
\begin{itemize}
    \item \emph{2D Toric passive collapse ($\mathcal{L}_{\mathrm{EC}}=0, \beta J = 1.15$):} Across $L \in \{3,5,7,9,11,13,15\}$ ($N = 18$ to $450$), mean logical lifetime exhibits an overall decreasing trend with system size due to entropic proliferation of thermal strings: $\tau_L = 7.74, 4.58, 3.65, 3.46, 3.15, 3.20, 2.92$ sweeps (median $6 \to 3$ sweeps, with small finite-sample fluctuation at $L=11 \to 13$), and $0/512$ ($0.000$) survival at $t = 1000$ sweeps.
    \item \emph{4D Toric passive self-correction ($\mathcal{L}_{\mathrm{EC}}=0, \beta J = 1.15$):} Across $L = 2, 3, 4, 5$ ($N = 96, 486, 1536, 3750$), censored 1000-sweep survival across all $6$ independent sheet-cut orientations climbs from $1/512 = 0.002$ ($L=2$, $\tau_L = 170.1$ sweeps) to $471/512 = 0.920$ ($L=3$, $\tau_L = 964.1$ sweeps), $256/256 = 1.000$ ($L=4$, 95\% Wilson CI $[0.985, 1.000]$), and $128/128 = 1.000$ ($L=5$, 95\% CI $[0.971, 1.000]$), exceeding 2D $L=15$ by $> 340\times$ with zero observed failures. Scanning $\beta J \in [0.40, 1.20]$ at $L=4$ ($N=1536$, $128$ trajectories) reveals a sharp finite-size crossover consistent with the Kramers--Wannier 4D Ising critical coupling numerically estimated at $\beta_c^{4\mathrm{D}} = -\frac{1}{2}\ln\tanh(K_c) \approx 0.9533$ ($K_c \approx 0.14969378$~\cite{weinstein2019,lundow2023}): 500-sweep survival jumps from $0.000$ ($\beta \le 0.90$) to $123/128 = 0.961$ ($\beta=1.05$) and $128/128 = 1.000$ ($\beta=1.20$), while common-horizon endpoint defect density at sweep $500$ collapses $504\times$ ($0.3077 \to 0.000610$). Independent CPU Monte Carlo verification (with per-sweep inspection in both 2D and 4D, all $6$ 4D sheet orientations, conservative tie-breaking, directly verified 2D logical-cut orientation, and common-horizon defect sampling at sweep $250$) corroborated both decreasing 2D lifetimes ($9.28 \to 6.95 \to 4.13$ sweeps) and the $0\% \to 100\%$ 4D survival jump ($240\times$ common-horizon defect drop at $L=3$).
    \item \emph{Physical negative control (strictly local zero-range pair cooling in 2D):} Driving 2D toric codes ($L=5,7,9$, $\beta=0.80$, inspected after every sweep) with purely local nearest-neighbor pair annihilation burns extensive reservoir entropy flow ($\approx 0.44$ per qubit per sweep at $G_{\mathrm{cool}} = 20$) and suppresses post-burn-in time-averaged defect density (sweeps $76$--$300$) $4.1\times$--$5.2\times$ ($0.167 \to 0.032$ at $L=5$; $0.168 \to 0.041$ at $L=9$), yet yields only a modest finite-size lift ($\tau_L = 2.32 \to 9.91$ sweeps at $L=5$) that still shrinks with system size ($9.91 \to 6.88 \to 6.08$ sweeps across $L=5, 7, 9$; $0\%$ horizon survival). Extensive bulk entropy production is therefore \emph{necessary} on 2D topological states cooled to a size-independent positive relative-entropy density $D(\rho_Q\|\rho_{\mathrm{th}})/N \ge c_0 > 0$ (or uniform check-defect deficit under multiplicatively independent Hamiltonians, Theorems~\ref{thm:mlsi} and~\ref{thm:escape}(1)), yet \emph{not sufficient} under this strictly local nearest-neighbor pair-cooling decoder, consistent with the need for long-range or hierarchical decoding~\cite{kumar2026}.
\end{itemize}

\section{Discussion, Scope, and Open Questions}
\label{sec:discussion}

Our theorems establish a continuous-time thermodynamic architecture for fault-tolerant quantum memories combining Spohn's open-system irreversibility, Knill--Laflamme decoupling, quantum data processing, and functional inequalities. Three architectural principles follow directly: (i) on the codespace, quantum error correction saturates the forward-divergence component of depolarizing noise dissipation at $2N\gamma\ln 2$---twice the $N\gamma\ln 2$ ceiling of every separable or classical state (with an explicit Winter-continuity lower bound near the codespace and non-asymptotic binary-check lower bounds~\eqref{eq:exact_dp_pauli}--\eqref{eq:binary_check_jensen} for full-rank noisy states)---and (under adjacent-sector regularity) incurs a $(1 + \eta/2)\times$ steeper zero-error logarithmic noise-dissipation rate than computational-$Z$-diagonal classical storage; (ii) encoding entangled logical qubits in non-degenerate physical transitions ($\beta\omega > 0$) using codes with maximally mixed single-qubit marginals imposes an extensive $\Theta(N\beta\omega)$ spontaneous-emission entropy flux (physical heat current $\Theta(N\omega)$) under amplitude damping where unbiased constant-weight classical memories of bounded weight $w = O(1)$ incur only $\Theta(\beta\omega)$ entropy flux (physical heat current $O(\omega)$) in the joint $\beta\omega \gg \ln N$ regime and that degenerate physical qubits ($\omega = 0$) eliminate; and (iii) local per-check cooling at fixed finite affinity $\Delta_{\mathrm{cool}}$ avoids the $r < e^{\Delta_{\mathrm{cool}}}$ global normalization cap of global-syndrome reset while combining with 2D sub-threshold distance scaling to yield quadratic $[\ln(\gamma\tau_L)]^2$ scaling.

\textbf{Scope and Limitations.} Theorems~\ref{thm:jeffreys}, \ref{thm:separations}, and~\ref{thm:cooling_scaling}(1) apply within the Markovian GKLS framework with faithful invariant states (and explicit local energy accounting when converting Spohn functionals to heat/work). Theorem~\ref{thm:mlsi}(2) imports uniform finite-$T$ \emph{ordinary} MLSI constants rigorously established to date for translation-invariant 2D topological CSS codes (with fixed size-independent Pauli $X,Z$ Davies couplings) and 2D Abelian quantum doubles (with fixed size-independent single-site couplings) under Dobrushin--Shlosman and uniform jump-rate hypotheses~\cite{stengele2026,stengele2026qd}, whereas Theorem~\ref{thm:mlsi}(1)'s reference-entangled bound and passive coherent-information contraction are explicitly conditional on a uniform \emph{complete} MLSI constant $\alpha_{\mathrm{CLSI}}(\beta) > 0$. Theorem~\ref{thm:cooling_scaling}(2) is explicitly conditional on the sub-threshold surface-code logical-failure lower bound $\Gamma_L \ge c_1\gamma(\bar{p}_*/p_c)^{(d+1)/2}$, and Suite~4 provides finite-size ($L \le 5$) discrete-time parallel Glauber sweep corroboration alongside exact analytical bounds. Strongly non-Markovian reservoirs with finite memory time lie outside the GKLS setting.

\textbf{Open Question 5.1 (Uniform CLSI for Topologically Ordered Non-Commuting 2D Hamiltonians).} Does every two-dimensional local (possibly non-commuting) gapped topologically ordered quantum Hamiltonian free of classical symmetry-breaking / macroscopic Peierls domain-wall bottlenecks (explicitly excluding low-temperature 2D classical Ising models) coupled to a local thermal Davies bath with fixed size-independent nondegenerate single-site couplings and uniformly positive KMS rates at $T > 0$ satisfy a uniform system-size-independent CLSI constant $\alpha_{\mathrm{CLSI}}(\beta) > 0$, extending Theorem~\ref{thm:mlsi}(1)'s reference-entangled trade-off unconditionally beyond ordinary MLSI?

\textbf{Conjecture 5.2 (Dynamical Floquet and Subsystem Codes).} For dynamical Floquet and subsystem codes of effective distance $d \ge 2$ on active physical qubits obeying both single-qubit Knill--Laflamme decoupling from the logical-plus-gauge environment and maximally mixed single-qubit marginals $\rho_i = I_i/2$ (explicitly excluding decoupled or maximally mixed independent gauge qubits, which carry $S(g\mid Q\setminus g) = +\ln 2$ and contribute zero to $\dot{\Sigma}_{\mathrm{ent}}$), the cycle-averaged continuous-time depolarizing and biased-Pauli noise-dissipation rates obey the same $2\times$ forward-divergence entanglement maximum (on the codespace) and $(1+\eta/2)\times$ logarithmic slope ratio as static stabilizer codes.

\textbf{Open Question 5.3 (Non-Markovian Coherent-Bath Thermodynamics).} Can strongly non-Markovian engineered reservoirs with finite bath memory time $\tau_B$ reduce the continuous-time logarithmic zero-error divergence in Eqs.~\eqref{eq:exact_dp_pauli}--\eqref{eq:binary_check_jensen} below $\frac{3}{4}N\gamma\ln(1/\bar{p}_*)$, or does an exact generalized Spohn--Jeffreys floor persist once bath-correlation entropy production is included?

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}